\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=2.35cm]{geometry}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{tcolorbox}
\usepackage{enumitem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{observation}[theorem]{Numerical observation}

\newcommand{\C}{\mathcal{C}}
\newcommand{\K}{\mathcal{K}}
\newcommand{\E}{\mathcal{E}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\rad}{\operatorname{rad}}

\title{\textbf{Cross-Energy of Dirichlet Partial Sums.\\ Part 10: The Caceres Prime Function}\\[4pt]
\large A square-root damped prime weight, its exact Prime Zeta structure,\\ and a dual spectrum of the Riemann zeros}
\author{Pedro Caceres\\[2pt]
\small Universidad Europea de Valencia\\
\small \href{mailto:pedrojesus.caceres@universidadeuropea.es}{pedrojesus.caceres@universidadeuropea.es}}
\date{October 2026; book edition, 2 November 2026.\\ \small Part 10 of the book-series \emph{Cross-Energy of Dirichlet Partial Sums} (forty-seven parts, Parts 0--46; block II: Primes and Euler products), formerly a standalone note. Part 0 is the guide and Part~1 \cite{CE1} gives the plan of the series.}

\begin{document}
\maketitle

\begin{abstract}\sloppy
We study the \emph{Caceres Prime Function}
\[
\C(s)=\sum_{n\ge 2}\frac{a(n)}{n^{s}},\qquad a(n)=\sum_{p^k\,\|\,n}\frac{\log p}{\sqrt{p^{k}}},
\]
the Dirichlet series of the additive function that weights each prime factor $p$ of $n$ by $\log p$ divided by the square root of the exact power of $p$ dividing $n$.

\emph{Structure.} We prove that $\C=\zeta\K$, where the \emph{prime kernel}, $\K(s)=\sum_p\log p\,(1-p^{-s})/(p^{s+1/2}-1)$, is an exact telescoping series of shifted derivatives of the Prime Zeta function. So $\K$ is meromorphic in $\Re s>-\frac14$, and the line $\Re s=-\frac14$ is a natural boundary. Every zero $\frac12+i\gamma$ of $\zeta$ produces two singular points of $\K$, at $i\gamma$ and $i\gamma/2$, which are poles unless $2\gamma$ is again an ordinate with twice the multiplicity (respectively $\gamma/2$ an ordinate with half the multiplicity, for $i\gamma/2$); the exponent $\frac12$ is the normalization that puts both families on the imaginary axis. More precisely, $\K(s)=-\frac{\zeta'}\zeta(s+\frac12)+\frac{\zeta'}\zeta(2s+\frac12)-\frac1{12s}+H(s)$, with $H$ holomorphic in a neighbourhood of $\Re s\ge0$.

\emph{RH criteria.} RH is equivalent to the holomorphy of $\K(s)-\frac1{s-1/2}+\frac1{2(s-1/4)}$ in $\Re s>0$. It is also equivalent to a bound $O(x^\varepsilon)$, or even a one-sided bound, for the remainder $R_b$ of the kernel's partial sums. Both are exact reformulations of RH, not proofs.

\emph{Mean value and explicit formula.} Unconditionally, $\sum_{n\le x}a(n)=\K(1)x+2\zeta(\frac12)\sqrt x+O(\sqrt x\,e^{-c_\ast\sqrt{\log x}})$, with the explicit bound $5.51\sqrt x$ for the error after the first term when $x\ge10^6$. Under RH, the Riesz mean of $a$ has an explicit formula in which every zero contributes the pure phases $x^{i\gamma}$ and $x^{i\gamma/2}$ at constant amplitude.

\emph{The Ces\`aro margin.} The kernel is Suzuki's one-variable margin $M$ seen at two scales. Unconditionally, $R_b(x)=\alpha(x)-\alpha(\sqrt x)+o(1)$, where $\alpha$ is the slope of the margin. Under RH, the kernel's Riesz margin is $M(N)-2M(\sqrt N)$. Its fluctuation has energy $2(\log\xi)''(\frac12)$, reduced by $2\gamma^{-2}$ for every pair of ordinates with $\gamma'=2\gamma$; the near pair $\gamma_{14}\approx2\gamma_4$ is visible in the data.

\emph{Zeros of $\C$.} A computer-assisted proof shows that $\C$ has a zero near $1.379+8.639\,i$, in the half-plane of absolute convergence, and Bohr's theory gives $\gg T$ such zeros up to height $T$. So $\C$ is not an $L$-function.

The theorems are proved here, except that Section~\ref{sec:margin} uses the formula for the margin and the almost periodicity of the slope from Part~11. Uncertified computations are labelled as numerical observations.
\end{abstract}

\begin{tcolorbox}[colback=gray!4,colframe=gray!45,title=\textbf{The Caceres Prime Function in five equations}]
\begin{align}
a(n)&=\sum_{p^k\|n}\frac{\log p}{\sqrt{p^k}} \tag{E1}\\
\C(s)&=\sum_{n\ge2}\frac{a(n)}{n^s}=\zeta(s)\,\K(s) \tag{E2}\\
\K(s)&=\sum_p\log p\;\frac{1-p^{-s}}{p^{s+1/2}-1} \tag{E3}\\
\K(s)&=\sum_{k\ge1}\Bigl[P'\bigl(k(s+\tfrac12)+s\bigr)-P'\bigl(k(s+\tfrac12)\bigr)\Bigr],\qquad P(s)=\sum_p p^{-s} \tag{E4}\\
\textstyle\sum_{n\le x}a(n)&=\K(1)\,x+2\zeta(\tfrac12)\sqrt x+o(\sqrt x),\qquad \K(1)=1.16046\ldots \tag{E5}\\
\K(s)&=-\frac{\zeta'}{\zeta}\bigl(s+\tfrac12\bigr)+\frac{\zeta'}{\zeta}\bigl(2s+\tfrac12\bigr)-\frac1{12s}+H(s) \tag{E6}
\end{align}
\end{tcolorbox}

\section{Introduction}

Three classical arithmetic functions measure the prime content of an integer $n=\prod p^{k_p}$:
\[
\log n=\sum_{p^k\|n}k\log p,\qquad
\log\rad(n)=\sum_{p\mid n}\log p,\qquad
\omega(n)=\sum_{p\mid n}1 .
\]
Their Dirichlet series are $-\zeta'(s)=\zeta(s)\bigl(-\tfrac{\zeta'}{\zeta}(s)\bigr)$, $-\zeta(s)P'(s)$ and $\zeta(s)P(s)$, where $P(s)=\sum_p p^{-s}$ is the Prime Zeta function. In each case $\zeta(s)$ appears multiplied by a function that is either $\zeta'/\zeta$ or a Prime Zeta object.

This paper studies the function obtained by \emph{damping} the contribution of each prime by the square root of its exact power,
\begin{equation}\label{eq:a}
a(n)=\sum_{p^k\|n}\frac{\log p}{p^{k/2}} .
\end{equation}
Thus $a(p)=\log p/\sqrt p$, $a(p^2)=\log p/p$, $a(6)=\frac{\log 2}{\sqrt2}+\frac{\log 3}{\sqrt3}$ and $a(12)=\frac{\log2}{2}+\frac{\log3}{\sqrt3}$. The damping makes $a$ distinguish primes, prime powers and composite numbers, while keeping the additive structure of $\log\rad$.

\begin{definition}[Caceres Prime Function]\label{def:C}
The \emph{Caceres Prime Function} is the Dirichlet series
\[
\C(s)=\sum_{n\ge2}\frac{a(n)}{n^s},\qquad \Re s>1 ,
\]
and its \emph{prime kernel} is $\K(s)=\C(s)/\zeta(s)$. We also write $A(x)=\sum_{n\le x}a(n)$ and $F(x)=\sum_{n\le x}a(n)\log(x/n)=\int_1^x A(t)\,\frac{dt}{t}$.
\end{definition}

\paragraph{Main results.}
\begin{enumerate}[leftmargin=*,itemsep=1pt]
\item \textbf{Structure} (Theorems~\ref{thm:fact}, \ref{thm:pz}, \ref{thm:poles}, \ref{thm:nb}). $\C=\zeta\K$; $\K$ is the Prime Zeta telescope (E4); it is meromorphic in $\Re s>-\frac14$, with natural boundary $\Re s=-\frac14$; each zero $\rho$ gives poles at $\rho-\frac12$ and $\frac12(\rho-\frac12)$.
\item \textbf{Critical damping} (Proposition~\ref{prop:damping}). $\frac12$ is the only exponent that puts both images of the critical line on the imaginary axis.
\item \textbf{RH criteria} (Theorems~\ref{thm:rh}, \ref{thm:Ctrans}, \ref{thm:landau}). RH $\Leftrightarrow$ $\K$ has no poles in $\Re s>0$ other than $\frac12,\frac14$ $\Leftrightarrow$ $R_b(x)=O(x^\varepsilon)$ $\Leftrightarrow$ $R_b(x)\ge-C_\varepsilon x^\varepsilon$.
\item \textbf{Mean value and explicit formula} (Theorems~\ref{thm:mean}, \ref{thm:second}, \ref{thm:explicitF}). An explicit $\sqrt x$ bound, the second term $2\zeta(\frac12)\sqrt x$, and, under RH, a constant-amplitude explicit formula for the Riesz mean.
\item \textbf{The Ces\`aro margin} (Section~\ref{sec:margin}). The decomposition (E6); the bridge $R_b(x)=\alpha(x)-\alpha(\sqrt x)+o(1)$; the kernel's margin $M(N)-2M(\sqrt N)$ under RH; its energy, and the pairs $\gamma'=2\gamma$ that reduce it.
\item \textbf{Zeros of the kernel} (Theorem~\ref{thm:zero}, Corollary~\ref{cor:manyzeros}). $\C$ vanishes in its half-plane of absolute convergence, $\gg T$ times up to height $T$.
\end{enumerate}

\paragraph{What the paper does not claim.} Theorem~\ref{thm:rh} is an exact reformulation of RH, not a proof. Every singularity of $\K$ in $\Re s>0$ comes from $\zeta'/\zeta$, so the construction cannot locate the zeros of $\zeta$ better than $\zeta'/\zeta$ itself. Its value is that it turns the zeros into a clean, explicit, computable signal, which we exploit numerically. In particular, Section~\ref{sec:margin} shows that the kernel carries exactly the information of $\Lambda$, at two scales. All results labelled Theorem, Proposition, Lemma or Corollary are proved in full; Theorem~\ref{thm:zero} is computer-assisted, with every error term bounded explicitly. Results labelled \emph{Numerical observation} are computations without certified error bounds. Parts 11 and 37 of the series \cite{CE11,CE37} treat Suzuki's margin and the $6k\pm1$ race.

\paragraph{Place in the book.} This is Part~10 of the series, in block II (Primes and Euler products). It builds on Part~9 \cite{CE9} (the prime zeta function $P(s)$, whose shifted derivatives make up the kernel $\K$), on Part~1 \cite{CE1} (the C-transform, used in Section~\ref{sec:ctl}) and on Part~11 \cite{CE11} (the Ces\`aro margin, used in Section~\ref{sec:margin}). It is used by Part~11, which reads the margin through the kernel, and by Part~37 \cite{CE37} (the $6k\pm1$ race).

\section{The arithmetic function}

\begin{lemma}[Elementary properties]\label{lem:basic}\leavevmode
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item $a$ is additive: $a(mn)=a(m)+a(n)$ whenever $\gcd(m,n)=1$.
\item $0<a(n)\le c_0\,\omega(n)$ for $n\ge2$, where $c_0=\max_p \frac{\log p}{\sqrt p}=\frac{\log 7}{\sqrt7}=0.7355\ldots$
\item $a=1*b$, where $b$ is supported on prime powers and
\[
b(p)=\frac{\log p}{\sqrt p},\qquad b(p^k)=\log p\,\bigl(p^{-k/2}-p^{-(k-1)/2}\bigr)\quad(k\ge2).
\]
Equivalently $b=\mu*a$, and for every $x\ge1$, $\sum_{n\le x}a(n)=\sum_{q\le x}b(q)\lfloor x/q\rfloor$, the sum over prime powers $q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) and (ii) follow directly from \eqref{eq:a}, since every term satisfies $\log p\,p^{-k/2}\le\log p\,p^{-1/2}$, and the function $t\mapsto\log t/\sqrt t$ is maximal at $t=e^2$. For (iii), fix $p$ and sum $b(p^j)$ over $1\le j\le k$. The sum telescopes to $\log p\,p^{-k/2}$, which is exactly the contribution of $p$ to $a(n)$ when $p^k\|n$. Summing over $p\mid n$ gives $\sum_{d\mid n}b(d)=a(n)$. Möbius inversion gives $b=\mu*a$, and summing $a=1*b$ over $n\le x$ gives the last identity.
\end{proof}

\section{The factorization theorem}

\begin{theorem}[Factorization]\label{thm:fact}
For $\Re s>1$,
\[
\boxed{\;\C(s)=\zeta(s)\,\K(s),\qquad \K(s)=\sum_p\log p\;\frac{1-p^{-s}}{p^{s+1/2}-1}\;}
\]
and the series for $\K$ converges absolutely for $\Re s>\frac12$.
\end{theorem}

\begin{proof}
Write each $n$ with $p^k\|n$ as $n=p^km$ with $p\nmid m$. Grouping the terms of $\C$ by the prime $p$ and the exponent $k$ gives
\[
\C(s)=\sum_p\log p\sum_{k\ge1}p^{-k/2}\,p^{-ks}\sum_{p\nmid m}m^{-s}
=\zeta(s)\sum_p\log p\,(1-p^{-s})\sum_{k\ge1}p^{-k(s+1/2)} .
\]
The inner geometric series equals $p^{-(s+1/2)}/(1-p^{-(s+1/2)})=1/(p^{s+1/2}-1)$. Rearranging is legitimate because all series converge absolutely for $\Re s>1$. For $\Re s>\frac12$, the general term of $\K$ is $O(\log p\,p^{-\Re s-1/2})$, which is summable.
\end{proof}

\begin{remark}
Equivalently, $\K(s)=\sum_{n}b(n)n^{-s}$ with $b$ as in Lemma~\ref{lem:basic}(iii). The factor $1-p^{-s}$ is essential: it removes the multiples of $p$ already counted by $\zeta(s)$. A naive guess with an $s$-independent denominator, such as $\sum_p\log p\,p^{-(s+1/2)}/(1-p^{-1/2})$, ignores the exponent $v_p(n)$ and is off by a factor of about $3$. With all $n\le10^8$ and the tail $\K(1)N^{1-s}/(s-1)+\zeta(\frac12)N^{1/2-s}/(s-\frac12)$, the direct series agrees with $\zeta(s)\K(s)$ to relative error $3\cdot10^{-11}$, $1\cdot10^{-12}$ and $9\cdot10^{-13}$ at $s=1.5,2,3$.
\end{remark}

\section{Exact relation with the Prime Zeta function}

Let $P(s)=\sum_p p^{-s}$, so that $P'(s)=-\sum_p\log p\,p^{-s}$. It is natural to embed $a$ in a one-parameter family:
\[
a_\alpha(n)=\sum_{p^k\|n}\frac{\log p}{p^{\alpha k}},\qquad \C_\alpha(s)=\sum_{n\ge2}\frac{a_\alpha(n)}{n^s},\qquad \K_\alpha=\C_\alpha/\zeta,
\]
so that $a=a_{1/2}$, $\C=\C_{1/2}$ and $\K=\K_{1/2}$.

\begin{theorem}[Prime Zeta structure]\label{thm:pz}
Let $\alpha\ge0$ and $w=s+\alpha$. For $\Re s>1$,
\[
\boxed{\;\C_\alpha(s)=\zeta(s)\sum_{k=1}^{\infty}\Bigl[P'(kw+s)-P'(kw)\Bigr]\;}
\]
In particular, for the Caceres Prime Function,
\begin{equation}\label{eq:pz}
\K(s)=\sum_{k\ge1}\Bigl[P'\bigl(k(s+\tfrac12)+s\bigr)-P'\bigl(k(s+\tfrac12)\bigr)\Bigr].
\end{equation}
\end{theorem}

\begin{proof}
The proof of Theorem~\ref{thm:fact} with $p^{-k/2}$ replaced by $p^{-\alpha k}$ gives
\[
\K_\alpha(s)=\sum_p\log p\,(1-p^{-s})\sum_{k\ge1}p^{-kw}=\sum_{k\ge1}\sum_p\log p\,\bigl(p^{-kw}-p^{-kw-s}\bigr).
\]
The inner sum is $-P'(kw)+P'(kw+s)$. The interchange of sums is justified by absolute convergence for $\Re s>1$.
\end{proof}

\begin{corollary}[Telescoping and the undamped case]\label{cor:alpha0}\leavevmode
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item $\displaystyle \K_\alpha(s)=\sum_{k\ge1}\int_0^{s}P''(kw+v)\,dv$: the kernel adds up the increments of $P'$ along the lattice $\{kw\}$ with step $s$.
\item For $\alpha=0$ we have $w=s$, so $P'(ks+s)=P'((k+1)s)$ and the series telescopes completely, since $P'(\sigma)\to0$ as $\sigma\to+\infty$:
\[
\C_0(s)=-\zeta(s)\,P'(s),\qquad a_0(n)=\log\rad(n).
\]
\end{enumerate}
\end{corollary}

So the Caceres Prime Function is the $\sqrt{\ }$-damped form of $\log\rad(n)$. Setting $\alpha=0$ collapses (E4) to a single term, while $\alpha=\frac12$ leaves a genuinely infinite telescope, whose first two terms carry all the singularities (Theorem~\ref{thm:poles}).

\begin{corollary}[Form in terms of $\zeta$ only]\label{cor:mobius}
Using $P'(s)=\sum_{m\ge1}\mu(m)\,\frac{\zeta'}{\zeta}(ms)$,
\[
\C_\alpha(s)=\zeta(s)\sum_{k\ge1}\sum_{m\ge1}\mu(m)\left[\frac{\zeta'}{\zeta}\bigl(m(kw+s)\bigr)-\frac{\zeta'}{\zeta}\bigl(mkw\bigr)\right].
\]
\end{corollary}

\section{Analytic continuation and the dual spectrum}\label{sec:poles}

Recall that $P'(w)$ is meromorphic in $\Re w>0$, where the line $\Re w=0$ is a natural boundary (Landau--Walfisz \cite{LW}). By Corollary~\ref{cor:mobius} with $k=1$, its poles in $\Re w>0$ are at $w=1/m$ for squarefree $m$ and at $w=\rho/m$ for the nontrivial zeros $\rho$ of $\zeta$. Moreover, $\frac{\zeta'}{\zeta}$ has residue $-1$ at $1$ and residue $m_\rho$ (the multiplicity) at $\rho$.

\begin{theorem}[Continuation and poles]\label{thm:poles}
$\K$ extends meromorphically to $\Re s>-\frac14$. In $\Re s>0$,
\begin{equation}\label{eq:split}
\K(s)=-P'\bigl(s+\tfrac12\bigr)+P'\bigl(2s+\tfrac12\bigr)+G(s),
\end{equation}
where $G$ is holomorphic in $\Re s>0$. Consequently, the poles of $\K$ in $\Re s>0$ are among the following:
\begin{center}
\begin{tabular}{lll}
\toprule
origin & pole & residue\\
\midrule
pole of $\zeta$ at $1$, first term & $s=\tfrac12$ & $+1$\\
pole of $\zeta$ at $1$, second term & $s=\tfrac14$ & $-\tfrac12$\\
zero $\rho=\beta+i\gamma$, first term & $s=\rho-\tfrac12$ & $-m_\rho$\\
zero $\rho=\beta+i\gamma$, second term & $s=\tfrac12(\rho-\tfrac12)$ & $+\tfrac12 m_\rho$\\
\bottomrule
\end{tabular}
\end{center}
The poles in the last two rows lie in $\Re s>0$ only if $\beta>\frac12$. Two poles in this list can coincide only if $\rho-\frac12=\frac12(\rho'-\frac12)$ for two zeros $\rho,\rho'$, that is, if $\rho'=2\rho-\frac12$.
\end{theorem}

\begin{proof}
In \eqref{eq:pz}, the $k$-th pair of terms involves $P'$ at arguments with real parts $k(\sigma+\frac12)$ and $(k+1)\sigma+\frac k2$, where $\sigma=\Re s$. Both are positive as soon as $\sigma>-\frac14$, and they grow linearly in $k$. Since $P'(w)=O(2^{-\Re w})$ as $\Re w\to\infty$, the series converges locally uniformly away from the poles, which gives the continuation.

For $\sigma>0$, write $\K(s)=\sum_p\log p\,(1-p^{-s})\sum_k p^{-k(s+1/2)}$ and separate the two terms $p^{-(s+1/2)}$ and $-p^{-(2s+1/2)}$ (both from $k=1$). Every remaining term $p^{-k(s+1/2)}$ or $p^{-s-k(s+1/2)}$ with $k\ge2$ has exponent with real part at least $\min(2\sigma+1,3\sigma+1)>1$. So the remaining sum $G(s)$ converges absolutely and locally uniformly, and $G$ is holomorphic in $\sigma>0$. This proves \eqref{eq:split}.

For the poles, apply Corollary~\ref{cor:mobius} to $P'(s+\frac12)$ and $P'(2s+\frac12)$. Their arguments have real part greater than $\frac12$ when $\sigma>0$. Hence only the $m=1$ term can be singular: for $m\ge2$, the points $\rho/m$ and $1/m$ have real part at most $\frac12$. The table follows by evaluating the residues of $\pm\frac{\zeta'}{\zeta}$ at $1$ and at $\rho$, divided by the derivative of the inner argument ($1$ for the first term, $2$ for the second).
\end{proof}

\begin{theorem}[Natural boundary]\label{thm:nb}
The line $\Re s=-\frac14$ is a natural boundary of $\K$ and of $\C$: neither function has a meromorphic continuation to any disc centred at a point of this line.
\end{theorem}

\begin{proof}
Split \eqref{eq:pz} as $\K(s)=P'(2s+\frac12)+H(s)$, where $H$ collects the terms $-P'(k(s+\frac12))$ for $k\ge1$ and $P'((k+1)s+\frac k2)$ for $k\ge2$. Their arguments have real parts $k(\sigma+\frac12)$ and $k(\sigma+\frac12)+\sigma$. For $\sigma>-\frac13$ and $k\ge2$, both are at least $\min\bigl(\tfrac13,\ 3\sigma+1\bigr)>0$, and for $k=1$ the first is $\sigma+\frac12>\frac16$. All these real parts grow linearly in $k$. As in the proof of Theorem~\ref{thm:poles}, $H$ is therefore meromorphic in $\Re s>-\frac13$.

Suppose $\K$ were meromorphic in a disc $D$ centred at $s_*$ with $\Re s_*=-\frac14$. Shrinking $D$, we may assume $D\subset\{\Re s>-\frac13\}$. Then $P'(2s+\frac12)=\K(s)-H(s)$ would be meromorphic in $D$, so $P'$ would be meromorphic in a disc $D'$ centred at $w_*=2s_*+\frac12$, a point of $\Re w=0$. Since $P'$ has only finitely many poles in $D'$, there is a point $w_1\in D'$ with $\Re w_1=0$ and a disc $D_1\subset D'$ around $w_1$ on which $P'$ is holomorphic. On $D_1$ the function $P(w_2)+\int_{w_2}^{w}P'(u)\,du$, with $w_2\in D_1$, $\Re w_2>0$, is holomorphic and agrees with $P$ on $D_1\cap\{\Re w>0\}$. So $P$ would continue analytically across the line at $w_1$. This contradicts the theorem of Landau and Walfisz \cite{LW} that $\Re w=0$ is a natural boundary of $P$.

Finally, if $\C$ were meromorphic in such a disc, so would be $\K=\C/\zeta$, because $\zeta$ is meromorphic and not identically zero.
\end{proof}

\begin{proposition}[Critical damping]\label{prop:damping}
Let $0<\alpha<1$, and assume RH unless $\alpha=\frac12$. In the expansion $\K_\alpha(s)=\sum_{k\ge1}\bigl[P'(k(s+\alpha)+s)-P'(k(s+\alpha))\bigr]$, a zero $\rho=\frac12+i\gamma_\rho$ on the critical line makes the two terms $-P'(s+\alpha)$ and $P'(2s+\alpha)$ singular at
\[
s=\bigl(\tfrac12-\alpha\bigr)+i\gamma_\rho\qquad\text{and}\qquad s=\tfrac12\bigl(\tfrac12-\alpha\bigr)+\tfrac{i\gamma_\rho}{2}.
\]
For $0<\alpha<\frac34$, and in particular for $\alpha=\frac12$, no term other than these two families is singular at these points. For $\alpha=\frac12$ the point $i\gamma$ of the first family coincides with a point of the second exactly when $2\gamma$ is an ordinate; the residue there is $-m_\gamma+\frac12m_{2\gamma}$. So $i\gamma$ is a pole unless $m_{2\gamma}=2m_\gamma$, and $i\gamma/2$ is a pole unless $\gamma/2$ is an ordinate with $m_{\gamma/2}=\frac12m_\gamma$. This case is unconditional: a term of the expansion with indices $(m,k)$ is singular at a point of the imaginary axis only if $\zeta$ has a zero of real part $mk/2$, which is $\ge1$ unless $m=k=1$; so a zero off the line cannot produce or cancel a singularity at these points. For $\alpha\ne\frac12$, under RH, the two families lie on the different lines $\Re s=\frac12-\alpha$ and $\Re s=\frac12(\frac12-\alpha)$, they are disjoint, and all their points are poles, with residues $-m_\rho$ and $\frac12m_\rho$. Without RH a hypothetical zero off the line could cancel one of them (a zero at $1-\alpha+2i\gamma_\rho$ would cancel the first-family point through $P'(2s+\alpha)$, and a zero at $\frac14+\frac\alpha2+\frac{i\gamma_\rho}2$ the second-family point through $-P'(s+\alpha)$), which is why RH is assumed. Both families lie on the imaginary axis if and only if $\alpha=\frac12$; this is the statement $\frac12-\alpha=0$, the usual normalization $\Lambda(n)/\sqrt n$.
\end{proposition}

\begin{proof}
By Corollary~\ref{cor:mobius}, the singularities of a term $\pm\mu(m)\frac{\zeta'}{\zeta}(m(as+b))$ coming from zeros $\rho'=\frac12+i\gamma'$ lie on the vertical line $\Re s=(\frac1{2m}-b)/a$. Here $(a,b)=(k,k\alpha)$ for $-P'(k(s+\alpha))$, and $(a,b)=(k+1,k\alpha)$ for $P'(k(s+\alpha)+s)$. The two families in the statement come from $m=1$ with $(a,b)=(1,\alpha)$ and $(2,\alpha)$, and lie on $\Re s=\frac12-\alpha$ and $\Re s=\frac12(\frac12-\alpha)$. We check every other $(m,k)$.

\emph{Terms $-P'(k(s+\alpha))$.} The real part is $\frac1{2mk}-\alpha$.
\begin{itemize}[itemsep=1pt]
\item It equals $\frac12-\alpha$ only if $mk=1$, which is the first family itself.
\item It equals $\frac12(\frac12-\alpha)$ only if $mk=2/(1+2\alpha)<2$, that is, $mk=1$. But then $\alpha=\frac12$ and this is again the first family.
\end{itemize}

\emph{Terms $P'((k+1)s+k\alpha)$.} The real part is $(\frac1{2m}-k\alpha)/(k+1)$.
\begin{itemize}[itemsep=1pt]
\item It equals $\frac12-\alpha$ iff $\alpha=\frac{k+1}2-\frac1{2m}$. For $k\ge2$ this forces $\alpha\ge1$. For $k=1$ it forces $m\ge2$ and $\alpha=1-\frac1{2m}\ge\frac34$.
\item It equals $\frac12(\frac12-\alpha)$ iff $\alpha(1-k)=\frac{k+1}2-\frac1m$. For $k\ge2$ the left side is $\le0$ and the right side is positive. For $k=1$ this forces $m=1$, which is the second family itself.
\end{itemize}

Singularities coming from the pole of $\zeta$ and from the trivial zeros are real. So for $0<\alpha<\frac34$ only the two dominant terms are singular at the stated points, and the residues follow as in Theorem~\ref{thm:poles}. Finally, $\frac12-\alpha=0$ iff $\alpha=\frac12$.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_damping.pdf}
\caption{Where the zeros of $\zeta$ (first 10 ordinates, assuming RH) land as poles of $\K_\alpha$. Shading marks $\Re s>0$. For $\alpha=\frac12$ both images, $i\gamma$ and $i\gamma/2$, lie exactly on the boundary $\Re s=0$, and the half-plane is free of zero-induced poles. Crosses mark the poles $1-\alpha$ and $\frac{1-\alpha}{2}$ inherited from the pole of $\zeta$.}
\label{fig:damping}
\end{figure}

Proposition~\ref{prop:damping} explains why $\frac12$ is the natural exponent. With $\alpha=\frac12$, the critical line of $\zeta$ is mapped onto the imaginary axis of $\K$, and the ordinates appear unchanged ($\gamma$) and halved ($\gamma/2$). We call $\{\gamma_n\}\cup\{\gamma_n/2\}$ the \emph{dual spectrum} of the Caceres Prime Function.

\section{A criterion for the Riemann Hypothesis}

\begin{theorem}\label{thm:rh}
Let
\[
\E(s)=\K(s)-\frac{1}{s-\frac12}+\frac{1}{2\,(s-\frac14)} .
\]
The Riemann Hypothesis holds if and only if $\E$ is holomorphic in $\Re s>0$.
\end{theorem}

\begin{proof}
($\Rightarrow$) Under RH every zero has $\beta=\frac12$, so by Theorem~\ref{thm:poles} the only poles of $\K$ in $\Re s>0$ are $\frac12$ (residue $1$) and $\frac14$ (residue $-\frac12$). Subtracting their principal parts leaves a holomorphic function.

($\Leftarrow$) Suppose there is a zero $\rho_0$ with $\beta_0>\frac12$. Define $\rho_{j+1}=2\rho_j-\frac12$ for as long as $\rho_{j+1}$ is again a zero of $\zeta$. Then $\Re\rho_j=\frac12+2^j(\beta_0-\frac12)$, which grows without bound, while every zero satisfies $\Re\rho<1$. So the chain stops at some $\rho_J$, and $2\rho_J-\frac12$ is not a zero. Look at the point $s_*=\rho_J-\frac12$. It satisfies $\Re s_*>0$ and $\Im s_*\ne0$, so $s_*\ne\frac12,\frac14$. By Theorem~\ref{thm:poles}, the first term contributes a pole with residue $-m_{\rho_J}\neq0$ at $s_*$. The only pole that could cancel it would come from the second term with $\rho'=2\rho_J-\frac12$, and that point is not a zero. Hence $\K$, and therefore $\E$, has a pole at $s_*$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:rh} is a reformulation of RH in the same family as the classical statement that $\zeta'/\zeta$ is holomorphic in $\Re s>\frac12$ except at $s=1$. Its interest lies in two features. First, the criterion is expressed through a function with explicit non-negative coefficients, $\C(s)=\zeta(s)\K(s)$. Second, the critical line becomes the imaginary axis, so the boundary of the criterion is the natural spectral line $s=it$.
\end{remark}

\section{The mean value of $a(n)$}

Throughout we use the explicit Chebyshev-type bounds of Rosser and Schoenfeld \cite{RS}:
\begin{equation}\label{eq:RS}
\theta(u)<1.01624\,u\quad(u>0),\qquad
\Bigl|\theta(u)-u\Bigr|<\frac{u}{2\log u}\quad(u\ge563),\qquad
\sum_{p\le y}\frac{\log p}{p}<\log y\quad(y>1).
\end{equation}

\begin{theorem}[Mean value with an explicit constant]\label{thm:mean}
For every $x\ge2$,
\[
\bigl|A(x)-\K(1)\,x\bigr|\le B(x):=5.0813\sqrt x+3.7263\,x^{1/4}+\frac{\log^2x}{\log2}+1.955\log x+2,
\]
where
\[
\K(1)=\sum_p\frac{\log p\,(1-p^{-1})}{p^{3/2}-1}.
\]
In particular $|A(x)-\K(1)x|\le5.51\sqrt x$ for all $x\ge10^6$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:basic}(iii), $A(x)=\sum_{d\le x}b(d)\lfloor x/d\rfloor$. Writing $\lfloor x/d\rfloor=x/d-\{x/d\}$ and using $\sum_d b(d)/d=\K(1)$ (an absolutely convergent series), we get
\begin{equation}\label{eq:Rdecomp}
R(x):=A(x)-\K(1)x=-x\sum_{d>x}\frac{b(d)}{d}-\sum_{d\le x}b(d)\Bigl\{\frac xd\Bigr\},
\qquad
|R(x)|\le x\sum_{d>x}\frac{|b(d)|}{d}+\sum_{d\le x}|b(d)|.
\end{equation}
We use $|b(p)|=\log p\,p^{-1/2}$, $|b(p^2)|\le\log p\,p^{-1/2}$ and $|b(p^k)|\le\log p\,p^{-(k-1)/2}\le\log p\,p^{-1}$ for $k\ge3$.

\emph{Head.} By partial summation and \eqref{eq:RS},
\[
\sum_{p\le y}\frac{\log p}{\sqrt p}=\frac{\theta(y)}{\sqrt y}+\frac12\int_2^y\frac{\theta(u)}{u^{3/2}}\,du\le 2.0325\sqrt y .
\]
The primes therefore give at most $2.0325\sqrt x$ and the prime squares at most $2.0325\,x^{1/4}$. For each $k\ge3$ with $2^k\le x$, the powers $p^k\le x$ give at most $\sum_{p\le x^{1/k}}\log p/p<\log x$, and there are fewer than $\log x/\log2$ such $k$.

\emph{Tail.} By partial summation and $\theta(u)<1.01624u$,
\[
x\sum_{p>x}\frac{\log p}{p^{3/2}}\le x\cdot\tfrac32\cdot1.01624\int_x^\infty u^{-3/2}du=3.0488\sqrt x,
\]
and in the same way
\[
x\sum_{p>\sqrt x}\frac{\log p}{p^{5/2}}\le1.6938\,x^{1/4}.
\]
For $k\ge3$, put $y=x^{1/k}$. If $p>y$ then $x/p^k\le(y/p)^3$, so the powers $p^k>x$ with $k\le\log x/\log2$ contribute at most
\[
\sum_k y^3\sum_{p>y}\log p\,p^{-4}\le\sum_k\tfrac43\cdot1.01624=1.355\cdot\frac{\log x}{\log 2}=1.955\log x .
\]
For $k>\log x/\log2$ every prime satisfies $p^k>x$. Using $p^{-(3k-1)/2}\le2^{-(3k-1)/2}(2/p)^4$ and $\sum_p\log p\,p^{-4}\le-\zeta'(4)<0.069$, these $k$ contribute at most $2.42\,x^{-1/2}\le2$.

Adding the head and the tail gives $B(x)$. The last claim follows because $B(x)/\sqrt x$ is decreasing for $x\ge e^4$ and $B(10^6)=5.5035\cdot10^3$.
\end{proof}

\begin{proposition}[Rigorous value of $\K(1)$]\label{prop:K1}
\[
1.16045671\le\K(1)\le1.16047301 .
\]
The value obtained from the Prime Zeta representation \eqref{eq:pz},
\[
\K(1)=\sum_{k\ge1}\Bigl[P'\bigl(\tfrac{3k}2+1\bigr)-P'\bigl(\tfrac{3k}2\bigr)\Bigr]=1.1604648419\ldots,
\]
lies in this interval. This value of the series is computed numerically and is not certified.
\end{proposition}

\begin{proof}
Write $\K(1)=\sum_{p\le P}T(p)+\sum_{p>P}T(p)$ with $T(p)=\log p\,(1-p^{-1})/(p^{3/2}-1)$ and $P=10^8$. For $p>P$ we have $T(p)=\log p\,p^{-3/2}\phi(p)$ with $1-P^{-1}\le\phi(p)\le1$. Moreover
\[
\sum_{p>P}\log p\,p^{-3/2}=-\theta(P)P^{-3/2}+\tfrac32\int_P^\infty\theta(u)u^{-5/2}du ,
\]
which lies in
\[
-\theta(P)P^{-3/2}+3P^{-1/2}\,[1-\eta,\,1+\eta],\qquad \eta=\frac1{2\log P},
\]
by \eqref{eq:RS}. The finite sum, of $5\,761\,455$ positive terms with total $1.160265$, and $\theta(10^8)=99\,987\,730.018\ldots$ were computed in double precision with sorted summation. The rounding error of the finite sum is at most $n\,u\sum|T|\le5.8\cdot10^6\cdot2^{-52}\cdot1.17<2\cdot10^{-9}$, including the relative error $\le2^{-52}$ of each logarithm and power. The error in $\theta(10^8)$ is at most $0.13$, which changes $\theta(P)P^{-3/2}$ by less than $10^{-12}$. Both are absorbed by widening the interval by $10^{-8}$, which the stated rounded endpoints already include.
\end{proof}

\begin{theorem}[The second term]\label{thm:second}
There is an absolute constant $c_\ast>0$ such that, unconditionally,
\[
\boxed{\;A(x)=\K(1)\,x+2\zeta(\tfrac12)\sqrt x+O\bigl(\sqrt x\,e^{-c_\ast\sqrt{\log x}}\bigr)\;}
\]
Under RH, the error term can be replaced by $O_\varepsilon(x^{1/3+\varepsilon})$.
\end{theorem}

\begin{proof}
\emph{Unconditional part.} In \eqref{eq:Rdecomp}, the prime powers $p^k$ with $k\ge2$ contribute $O(x^{1/4})$, as shown in the proof of Theorem~\ref{thm:mean}. Hence
\[
R(x)=-x\,S(x)-U(x)+O(x^{1/4}),\qquad S(x)=\sum_{p>x}\frac{\log p}{p^{3/2}},\qquad U(x)=\sum_{p\le x}\frac{\log p}{\sqrt p}\Bigl\{\frac xp\Bigr\}.
\]
By the prime number theorem with the de la Vall\'ee Poussin error term, $\theta(u)=u+E(u)$ with $E(u)\ll u\,e^{-c_2\sqrt{\log u}}$. Then
\[
S(x)=\int_x^\infty u^{-3/2}\,du+\int_x^\infty u^{-3/2}\,dE(u)=2x^{-1/2}+O\bigl(x^{-1/2}e^{-c_2\sqrt{\log x}}\bigr).
\]

For $U(x)$, fix an integer $J\ge2$. The primes $p\le x/J$ contribute at most $2.0325\sqrt{x/J}$. On each interval $x/(m+1)<u\le x/m$ with $1\le m<J$, we have $\{x/u\}=x/u-m$, so the corresponding part of $U$ is $\int g_m\,d\theta$ with the smooth function $g_m(u)=xu^{-3/2}-mu^{-1/2}$. On that interval $0\le g_m(u)\le((m+1)/x)^{1/2}$ and $\int|g_m'|\ll m^{1/2}x^{-1/2}$. Integrating by parts against $E$, each interval contributes $\int g_m\,du+O\bigl(\sqrt x\,m^{-1/2}e^{-c_2\sqrt{\log(x/J)}}\bigr)$. Summing over $m<J$,
\[
U(x)=\int_{x/J}^{x}\frac{\{x/u\}}{\sqrt u}\,du+O\bigl(\sqrt{x/J}+\sqrt{xJ}\,e^{-c_2\sqrt{\log(x/J)}}\bigr).
\]
With $u=x/w$, the integral equals
\[
\sqrt x\int_1^{J}\{w\}w^{-3/2}\,dw=\sqrt x\,I+O(\sqrt{x/J}),\qquad I=\int_1^\infty\{w\}w^{-3/2}\,dw .
\]
Taking $J=\lfloor e^{(c_2/2)\sqrt{\log x}}\rfloor$ makes all error terms $O(\sqrt x\,e^{-c_\ast\sqrt{\log x}})$. Hence $R(x)=-(2+I)\sqrt x+O(\sqrt x\,e^{-c_\ast\sqrt{\log x}})$.

Finally, the classical formula $\zeta(s)=\frac{s}{s-1}-s\int_1^\infty\{w\}w^{-s-1}dw$, valid for $\Re s>0$ \cite[(2.1.5)]{Tit}, gives at $s=\frac12$ the identity $\zeta(\frac12)=-1-\frac12I$. Therefore $-(2+I)=2\zeta(\frac12)$.

\emph{Under RH.} Let $c_x=1+1/\log x$ and $x^{1/2}\le T\le x$. Since $0<a(n)\le c_0\,\omega(n)\le c_0\log n/\log2$ and $\C(\sigma)\ll(\sigma-1)^{-1}$ as $\sigma\to1^+$, the truncated Perron formula \cite[Lemma 3.12]{Tit} gives
\[
A(x)=\frac1{2\pi i}\int_{c_x-iT}^{c_x+iT}\C(s)\,x^s\frac{ds}{s}+O\Bigl(\frac{x\log^2x}{T}\Bigr).
\]
Fix $\delta\in(0,\frac14)$. Under RH, $\K$ is holomorphic in $\Re s>0$ apart from the poles $\frac12$ and $\frac14$ (Theorem~\ref{thm:poles}). Moreover, every argument of $\zeta'/\zeta$ appearing in Corollary~\ref{cor:mobius} has real part at least $\frac12+\delta$ when $\Re s\ge\delta$.

Under RH, the partial fraction formula $\frac{\zeta'}{\zeta}(u)=\sum_{|\Im u-\gamma|<1}\frac1{u-\rho}+O(\log|\Im u|)$ \cite[Ch.~15]{Dav} gives $\frac{\zeta'}{\zeta}(u)\ll_\delta\log(|\Im u|+2)$ for $\frac12+\delta\le\Re u\le2$, since there $|u-\rho|\ge\delta$. For $\Re u\ge2$, $\zeta'/\zeta(u)$ is bounded by $\sum_n\Lambda(n)n^{-2}$. Hence $\K(s)\ll_\delta\log(|t|+2)$ for $\Re s\ge\delta$. RH also implies the Lindel\"of hypothesis \cite[\S14.2]{Tit}, so $\zeta(\sigma+it)\ll|t|^{\max(0,\frac12-\sigma)+\varepsilon}$ for $\sigma\ge\delta$.

Move the segment to $\Re s=\delta$. The residues at $s=1,\frac12,\frac14$ are $\K(1)x$, $2\zeta(\frac12)\sqrt x$ and $-2\zeta(\frac14)x^{1/4}$. The new vertical segment contributes $\ll x^{\delta}T^{1/2-\delta+2\varepsilon}$, and the horizontal segments contribute $\ll x^{1+\varepsilon}/T$. With $T=x^{2/3}$ and $\delta=\varepsilon$, all error terms, including $x^{1/4}$, are $O(x^{1/3+3\varepsilon})$.
\end{proof}

Table~\ref{tab:mean} illustrates Theorem~\ref{thm:second}: the ratio $(A(x)-\K(1)x)/\sqrt x$ approaches $2\zeta(\frac12)=-2.92071$, and numerically, over $10\le x\le10^8$, the ratio $|R(x)|/B(x)$ never exceeds $0.562$.

\begin{table}[ht]
\centering
\caption{Mean value of $a(n)$. The last column is $R_2(x)=A(x)-\K(1)x-2\zeta(\frac12)\sqrt x+2\zeta(\frac14)x^{1/4}$.}
\label{tab:mean}
\begin{tabular}{rrrr}
\toprule
$x$ & $A(x)$ & $(A(x)-\K(1)x)/\sqrt x$ & $R_2(x)$\\
\midrule
$10^3$ & $1\,077.489$ & $-2.6239$ & $0.238$\\
$10^4$ & $11\,330.017$ & $-2.7463$ & $1.174$\\
$10^5$ & $115\,150.436$ & $-2.8336$ & $-1.363$\\
$10^6$ & $1\,157\,597.587$ & $-2.8673$ & $2.018$\\
$10^7$ & $11\,595\,503.533$ & $-2.8919$ & $-0.261$\\
$10^8$ & $116\,017\,439.601$ & $-2.9045$ & $-0.154$\\
\bottomrule
\end{tabular}
\end{table}

\section{The explicit formula: the zeros at constant amplitude}\label{sec:explicit}

We now prove the explicit formula for the Riesz mean $F(x)=\sum_{n\le x}a(n)\log(x/n)$ under RH. For $c>1$, Perron's formula
\[
F(x)=\frac1{2\pi i}\int_{(c)}\C(s)\,x^s\,\frac{ds}{s^2}
\]
holds with an absolutely convergent integral, since $\frac1{2\pi i}\int_{(c)}y^s s^{-2}ds$ equals $\log y$ for $y\ge1$ and $0$ for $0<y<1$.

\begin{lemma}[Poles of $\K$ near the imaginary axis]\label{lem:polesneg}
Assume RH. The poles of $\K$ in $\Re s>-\frac1{12}$ are contained in the set
\[
\tfrac12,\quad \tfrac14,\quad 0,\quad \pm i\gamma,\quad \pm\tfrac{i\gamma}{2},
\]
where $\gamma$ runs over the positive ordinates of the zeros. All of them are simple. The residues are $1$ at $\frac12$, $-\frac12$ at $\frac14$, $-\frac1{12}$ at $0$, $-m_\gamma$ from the first family at $i\gamma$, and $+\frac12m_\gamma$ from the second family at $\frac{i\gamma}{2}$. Where the two families meet, at $\gamma=\gamma'/2$, the residues add, and the point is a pole unless $-m_\gamma+\frac12m_{\gamma'}=0$. That cannot happen if the zeros are simple. The points $\frac12,\frac14,0$ are always poles.
\end{lemma}

\begin{proof}
By Corollary~\ref{cor:mobius}, $\K$ is a locally uniformly convergent sum of terms $\pm\mu(m)\frac{\zeta'}{\zeta}\bigl(m(\alpha s+\beta)\bigr)$, with $(\alpha,\beta)=(k,\frac k2)$ (sign $-$) or $(k+1,\frac k2)$ (sign $+$). Each term has simple poles where $m(\alpha s+\beta)\in\{1\}\cup\{\rho\}\cup\{-2,-4,\dots\}$, that is, at
\[
s=\frac{1/m-\beta}{\alpha},\qquad s=\frac{\rho/m-\beta}{\alpha},\qquad s=\frac{-2j/m-\beta}{\alpha}.
\]
Under RH $\Re\rho=\frac12$. A direct check over $(m,k)$ shows the following. The real parts of these points that are $>-\frac1{12}$ are $\frac12$ (only $m=k=1$, first type), $\frac14$ (only $m=k=1$, second type) and $0$. The value $0$ arises from the pole of $\zeta$ for $mk=2$, and from the zeros only for $m=k=1$, at $i\gamma$ and $i\gamma/2$. The next values are $-\frac1{12}$ (real, $m=3$, $k=1$, second type), then $-\frac18$, $-\frac16$, and so on. The trivial zeros give real parts $\le-\frac14$.

The residue of $\frac{\zeta'}{\zeta}(m(\alpha s+\beta))$ is $-1/(m\alpha)$ at a pole coming from $1$, and $m_\rho/(m\alpha)$ at a pole coming from $\rho$. At $s=0$ the four contributions are $-\frac12+\frac14+\frac12-\frac13=-\frac1{12}$, from $(m,k)=(2,1)$ and $(1,2)$ of each type.
\end{proof}

\begin{theorem}[Explicit formula for $F$ under RH]\label{thm:explicitF}
Assume RH and let $-\frac1{12}<\sigma_0<0$. For $x\ge1$,
\[
\begin{aligned}
F(x)={}&\K(1)\,x+4\zeta(\tfrac12)\sqrt x-8\zeta(\tfrac14)\,x^{1/4}+\tfrac1{48}\log^2x+c_1\log x+c_0\\
&+2\Re\sum_{\gamma>0}\frac{m_\gamma}{\gamma^2}\Bigl[\zeta(i\gamma)\,x^{i\gamma}-2\,\zeta\bigl(\tfrac{i\gamma}{2}\bigr)\,x^{i\gamma/2}\Bigr]+O_{\sigma_0}\bigl(x^{\sigma_0}\bigr).
\end{aligned}
\]
Here $c_1$ and $c_0$ are the coefficients in the Laurent expansion $\C(s)=\frac{1}{24s}+c_1+c_0s+O(s^2)$ at $s=0$, and the series over the zeros converges absolutely. In particular, $F(x)$ minus its smooth part is a uniformly almost periodic function of $\log x$, with frequencies in $\{\pm\gamma\}\cup\{\pm\gamma/2\}$, up to $O(x^{-1/12+\varepsilon})$.
\end{theorem}

\begin{proof}
\emph{Step 1: bounds on vertical lines.} Let $\sigma=\sigma_0$. In \eqref{eq:pz} the arguments of $P'$ have real parts
\[
\tfrac12+\sigma_0\in(\tfrac5{12},\tfrac12),\quad \tfrac12+2\sigma_0\in(\tfrac13,\tfrac12),\quad 1+2\sigma_0\in(\tfrac56,1),\quad 1+3\sigma_0\in(\tfrac34,1),
\]
and greater than $1$ for the terms with $k\ge3$. Expanding each $P'$ by Corollary~\ref{cor:mobius}, the terms whose argument has real part greater than $1$ are bounded uniformly, since $|\frac{\zeta'}{\zeta}(u)|\le|\frac{\zeta'}{\zeta}(\Re u)|$ there. They are summable in $m$ and $k$ because $|\frac{\zeta'}{\zeta}(u)|\le C\,2^{-\Re u}$ for $\Re u\ge2$. Only finitely many terms remain: $\frac{\zeta'}{\zeta}$ at real parts $\frac12+\sigma_0$, $\frac12+2\sigma_0$, $1+2\sigma_0$, $1+3\sigma_0$ and $1+4\sigma_0$, none of which equals $\frac12$.

For a real part $\sigma_u\in(\frac12,2]$, RH and the partial fraction formula give $\frac{\zeta'}{\zeta}(u)\ll\log|\Im u|/(\sigma_u-\frac12)$. For $\sigma_u<\frac12$, the functional equation gives $\frac{\zeta'}{\zeta}(u)=-\frac{\zeta'}{\zeta}(1-u)+O(\log|\Im u|)$, which reduces to the previous case. Hence
\[
\K(\sigma_0+it)\ll_{\sigma_0}\log(|t|+2).
\]
By convexity \cite[\S5.1]{Tit}, $\zeta(\sigma+it)\ll(|t|+2)^{1/2-\sigma_0}\log(|t|+2)$ uniformly for $\sigma_0\le\sigma\le2$.

\emph{Step 2: horizontal lines.} Choose $T_j\in[j,j+1]$ with $|T_j-\gamma|\ge c/\log j$ and $|2T_j-\gamma|\ge c/\log j$ for every ordinate $\gamma$. This is possible for a small absolute $c>0$, since $[j-1,j+3]$ and $[2j-2,2j+4]$ contain $O(\log j)$ ordinates. On $\Im s=T_j$, $\sigma_0\le\Re s\le2$, only the two arguments $s+\frac12$ and $2s+\frac12$ cross the critical line. For them the partial fraction formula gives $\frac{\zeta'}{\zeta}\ll\log^2T_j$. All other arguments stay at distance at least $\frac16$ from $\Re u=\frac12$, which gives $\ll\log T_j$. Hence $\K(\sigma+iT_j)\ll\log^2T_j$.

\emph{Step 3: residues.} Apply the residue theorem to the rectangle with vertices $\sigma_0\pm iT_j$ and $2\pm iT_j$. By Lemma~\ref{lem:polesneg} the poles of $\C(s)x^s/s^2$ inside are as follows. The first family is cut at $\gamma<T_j$ and the second at $\gamma<2T_j$; both cutoffs tend to infinity.
\begin{itemize}[itemsep=1pt]
\item $s=1$, residue $\K(1)x$;
\item $s=\frac12$ and $s=\frac14$, residues $\zeta(\frac12)\cdot1\cdot x^{1/2}/\frac14=4\zeta(\frac12)\sqrt x$ and $\zeta(\frac14)(-\frac12)x^{1/4}/\frac1{16}=-8\zeta(\frac14)x^{1/4}$;
\item the triple pole at $s=0$, where $\C(s)=\frac{\zeta(0)\cdot(-1/12)}{s}+\cdots=\frac1{24s}+c_1+c_0s+\cdots$, with residue $\frac1{48}\log^2x+c_1\log x+c_0$;
\item $s=\pm i\gamma$, with residue $\zeta(i\gamma)(-m_\gamma)x^{i\gamma}/(i\gamma)^2=m_\gamma\zeta(i\gamma)x^{i\gamma}/\gamma^2$ and its conjugate;
\item $s=\pm\frac{i\gamma}2$, with residue $\zeta(\frac{i\gamma}2)\frac{m_\gamma}2x^{i\gamma/2}/(\frac{i\gamma}2)^2=-2m_\gamma\zeta(\frac{i\gamma}2)x^{i\gamma/2}/\gamma^2$ and its conjugate.
\end{itemize}
Here $\zeta(\pm i\gamma)\ne0$, since $\zeta$ has no zeros on $\Re s=0$.

\emph{Step 4: limits.} On the horizontal sides, the integrand is $\ll x^2\,T_j^{1/2-\sigma_0}\log^3T_j/T_j^2\to0$. The left side converges absolutely as $T_j\to\infty$, because $\int(|t|+2)^{1/2-\sigma_0-2}\log^2(|t|+2)\,dt<\infty$, and it is $\ll x^{\sigma_0}$. Finally, $|\zeta(i\gamma)|=|\chi(i\gamma)||\zeta(1-i\gamma)|\ll\gamma^{1/2}\log\gamma$, and likewise $|\zeta(i\gamma/2)|\ll\gamma^{1/2}\log\gamma$. Since $\sum_\gamma m_\gamma\gamma^{-3/2}\log\gamma<\infty$, the residue sums converge absolutely to the full series.
\end{proof}

\paragraph{The formula for $A$.} Formally differentiating, or repeating the argument with $1/s$ in place of $1/s^2$, gives the corresponding expansion for $A(x)$:
\begin{equation}\label{eq:explicit}
A(x)\approx\K(1)x+2\zeta(\tfrac12)\sqrt x-2\zeta(\tfrac14)x^{1/4}+\tfrac1{24}\log x+c_1
+2\Re\sum_{\gamma>0}m_\gamma\Bigl[-\frac{\zeta(i\gamma)}{i\gamma}\,x^{i\gamma}+\frac{\zeta(i\gamma/2)}{i\gamma}\,x^{i\gamma/2}\Bigr],
\end{equation}
where the sum is not absolutely convergent. We use \eqref{eq:explicit} only as the model in the spectral comparison below. Rigorous statements about $A$ are Theorems~\ref{thm:mean} and~\ref{thm:second}.

\paragraph{Why this matters.} In the explicit formula for $\psi(x)=\sum_{n\le x}\Lambda(n)$, a zero contributes $x^{\rho}/\rho=x^{1/2+i\gamma}/\rho$, an oscillation whose amplitude grows like $\sqrt x$. The square-root damping in (E1) removes exactly this growth. In Theorem~\ref{thm:explicitF} every zero contributes a \emph{pure phase} $x^{i\gamma}$, and a second copy $x^{i\gamma/2}$, at constant amplitude. By contrast, a zero off the line would make $\K$ have a pole in $\Re s>0$ (Theorem~\ref{thm:rh}), and the corresponding term would grow like a positive power of $x$.

\subsection*{Numerical verification}

We computed $a(n)$ for all $n\le10^8$ and used the 96 zeros with $\gamma<230$ (Appendix~\ref{app:num}). After removing the smooth terms:
\begin{itemize}[itemsep=1pt]
\item the fitted coefficients of $\log x$ in $A$ and of $\log^2x$ in $F$ are $0.0459$ and $0.0226$, about $10\%$ above the proved values $\frac1{24}=0.0417$ and $\frac1{48}=0.0208$ (no error bars);
\item the residual of $F$ follows the zero sum of Theorem~\ref{thm:explicitF} with correlation $0.96$--$0.99$ in every decade between $10^3$ and $10^8$;
\item the windowed Fourier transform $\Phi(t)$ of the residual of $A$ in the variable $\log x$ reproduces the predicted spectrum with correlation $0.985$ over $5\le t\le60$, and the main peaks agree to within a few percent (Figure~\ref{fig:spec}, Table~\ref{tab:peaks}).
\end{itemize}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_spectrum.pdf}
\caption{Spectrum of the arithmetic oscillation of $A(x)=\sum_{n\le x}a(n)$ in the variable $\log x$, computed with all $n\le10^8$ (solid), against the spectrum of the explicit formula \eqref{eq:explicit} with 96 zeros (dashed). Upper ticks mark $\gamma_n$ and lower ticks mark $\gamma_n/2$.}
\label{fig:spec}
\end{figure}

\begin{table}[ht]
\centering
\caption{Largest spectral peaks of the residual of $A$: measured height against the height predicted by \eqref{eq:explicit}. The last column gives the nearest frequency of the dual spectrum. With a frequency resolution of about $0.9$, nearby frequencies merge.}
\label{tab:peaks}
\begin{tabular}{ccccc}
\toprule
$t$ & measured & predicted & difference & nearest\\
\midrule
$7.02$ & $0.1848$ & $0.1798$ & $2.8\%$ & $\gamma_1/2=7.07$\\
$12.53$ & $0.1075$ & $0.1047$ & $2.6\%$ & $\gamma_3/2=12.51$\\
$16.50$ & $0.1726$ & $0.1727$ & $0.1\%$ & $\gamma_5/2=16.47$\\
$18.75$ & $0.1798$ & $0.1759$ & $2.2\%$ & $\gamma_6/2=18.79$\\
$26.52$ & $0.1358$ & $0.1422$ & $4.6\%$ & $\gamma_{11}/2=26.49$\\
$36.02$ & $0.1244$ & $0.1224$ & $1.6\%$ & $\gamma_{18}/2=36.03$\\
$37.63$ & $0.1211$ & $0.1293$ & $6.4\%$ & $\gamma_6=37.59$\\
$44.25$ & $0.1204$ & $0.1205$ & $0.1\%$ & $\gamma_{25}/2=44.40$\\
\bottomrule
\end{tabular}
\end{table}

\section{The C-transformation and the Laplace transform of the kernel}\label{sec:ctl}

\subsection{The C-transformation}
The C-transformation \cite{CP} measures the difference between a discrete sum and its continuous counterpart. For a weight $w$ with continuous density $m_w$ and a test function $f$,
\[
C_N(f;w)=\sum_{n\le N}w(n)f(n)-\int_1^N m_w(x)f(x)\,dx .
\]
For $w=1$, $m_w=1$ and $f(x)=x^{-s}$, its limit is $\zeta(s)+\frac1{1-s}$.

We apply it with $f(x)=x^{-s}$ to the kernel weight $b$ (Lemma~\ref{lem:basic}) and to $a$. For each weight we use as density the function whose Mellin transform is the principal part of $\K$ (respectively $\C$) at its real poles $\frac12,\frac14,0$ (respectively $1,\frac12,\frac14,0$):
\[
m_b(x)=x^{-1/2}-\tfrac12x^{-3/4}-\tfrac1{12}x^{-1},\qquad
m_a(x)=\K(1)+\zeta(\tfrac12)x^{-1/2}-\tfrac12\zeta(\tfrac14)x^{-3/4}+\tfrac1{24}x^{-1}.
\]
The three terms of $m_b$ correspond to the poles of $\K$ at $\frac12,\frac14,0$, with residues $1,-\frac12,-\frac1{12}$ (Theorem~\ref{thm:poles} and Proposition~\ref{prop:meanzero} below). We write
\[
B(x)=\sum_{n\le x}b(n),\qquad M_b(x)=\int_1^xm_b=2\sqrt x-2x^{1/4}-\tfrac1{12}\log x,\qquad R_b(x)=B(x)-M_b(x),
\]
and similarly $M_a(x)=\int_1^xm_a$ and $R_a(x)=A(x)-M_a(x)$.

\begin{proposition}[$\E$ is the C-transform of the kernel]\label{prop:Ctrans}
For every $N\ge1$ and every $s$,
\[
C_N(x^{-s};b)=R_b(N)N^{-s}+s\int_1^NR_b(x)\,x^{-s-1}dx .
\]
For $\Re s>1$, the limit as $N\to\infty$ exists and
\[
\boxed{\;\lim_{N\to\infty}C_N(x^{-s};b)=\E(s)+\frac1{12s}=s\int_1^\infty R_b(x)\,x^{-s-1}\,dx\;}
\]
\end{proposition}

\begin{proof}
Since $B(1)=M_b(1)=0$, Stieltjes integration by parts gives
\[
C_N=\int_{1}^{N}x^{-s}\,d(B-M_b)(x)=R_b(N)N^{-s}+s\int_1^NR_bx^{-s-1}dx .
\]
For $\Re s>1$, $\sum b(n)n^{-s}=\K(s)$ and
\[
\int_1^\infty m_b(x)x^{-s}dx=\frac1{s-\frac12}-\frac1{2(s-\frac14)}-\frac1{12s},
\]
and the difference is $\E(s)+\frac1{12s}$.
\end{proof}

\begin{lemma}\label{lem:RbRH}
Under RH, $R_b(x)=O(\log^3x)$.
\end{lemma}

\begin{proof}
Under RH, $\theta(u)=u+\Delta(u)$ with $\Delta(u)\ll\sqrt u\log^2u$ \cite[Ch.~18]{Dav}. Hence
\[
\sum_{p\le x}\frac{\log p}{\sqrt p}=\int_{2^-}^xu^{-1/2}\,d\theta(u)=2\sqrt x+O(1)+\frac{\Delta(x)}{\sqrt x}+\frac12\int_2^x\frac{\Delta(u)}{u^{3/2}}\,du=2\sqrt x+O(\log^3x).
\]
The prime squares contribute $\sum_{p\le\sqrt x}\log p\,(p^{-1}-p^{-1/2})$. By Mertens' theorem and the previous line with $x$ replaced by $\sqrt x$, this equals $-2x^{1/4}+O(\log^3x)$. The powers $p^k$ with $k\ge3$ contribute $O(\log^2x)$, as in the proof of Theorem~\ref{thm:mean}. So $B(x)=2\sqrt x-2x^{1/4}+O(\log^3x)$, and the term $\frac1{12}\log x$ is absorbed in the error.
\end{proof}

\begin{theorem}[RH as a constant-scale statement]\label{thm:Ctrans}
The following are equivalent:
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item the Riemann Hypothesis;
\item $C_N(x^{-s};b)$ converges as $N\to\infty$ for every $s$ with $\Re s>0$;
\item $R_b(x)=O_\varepsilon(x^\varepsilon)$ for every $\varepsilon>0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i)$\Rightarrow$(iii) is Lemma~\ref{lem:RbRH}.

(iii)$\Rightarrow$(ii): by Proposition~\ref{prop:Ctrans}, $R_b(N)N^{-s}\to0$ and the integral converges absolutely when $\Re s>\varepsilon$.

(ii)$\Rightarrow$(i): suppose $C_N(x^{-\varepsilon};b)$ converges, and put $G(y)=\int_1^yx^{-\varepsilon}d(B-M_b)$. Then
\[
R_b(N)=\int_1^Nx^{\varepsilon}\,dG(x)=N^\varepsilon\bigl(G(N)-G(\infty)\bigr)-\varepsilon\int_1^Nx^{\varepsilon-1}\bigl(G(x)-G(\infty)\bigr)dx+O(1)=o(N^\varepsilon).
\]
So (iii) holds, and the integral of Proposition~\ref{prop:Ctrans} converges locally uniformly in $\Re s>0$. It therefore defines a holomorphic function there, which agrees with $\E(s)+\frac1{12s}$ for $\Re s>1$. Hence $\E$ is holomorphic in $\Re s>0$, and Theorem~\ref{thm:rh} gives RH.
\end{proof}

\begin{remark}
By partial summation,
\[
\sum_{p\le x}\frac{\log p}{\sqrt p}-2\sqrt x=\frac{\theta(x)-x}{\sqrt x}+\frac12\int_2^x\frac{\theta(u)-u}{u^{3/2}}\,du+O(1).
\]
Moreover $R_b(x)=D(x)-D(\sqrt x)+O(\log^2x)$ with $D(y)=\sum_{p\le y}\log p/\sqrt p-2\sqrt y$, and iterating this in $x\mapsto\sqrt x$ recovers $D$ from $R_b$. So Theorem~\ref{thm:Ctrans} is von Koch's criterion $\theta(x)-x=O(x^{1/2+\varepsilon})$ written in normalized form. The $\sqrt{\ }$-damping of $\C$ moves the RH scale from $x^{1/2}$ to the constant scale: RH says that the discrete-minus-continuous difference of the prime kernel stays $O(x^\varepsilon)$.
\end{remark}

\begin{proposition}[C-transform of $\C$]\label{prop:CtransC}
$C_N(x^{-s};a)$ converges unconditionally for $\Re s\ge\frac12$, and under RH for $\Re s>\frac13$. The limit is
\[
\widehat\C(s)=\C(s)-\frac{\K(1)}{s-1}-\frac{\zeta(\frac12)}{s-\frac12}+\frac{\zeta(\frac14)}{2(s-\frac14)}-\frac1{24s}.
\]
If $\K$ has a pole on $\Re s=0$ (in particular, unconditionally, at $s=i\gamma_1/2$, where no first-family pole can cancel it because $\gamma_1$ is the least ordinate), the C-transform of $\C$ converges in no half-plane $\Re s>\sigma$ with $\sigma<0$.
\end{proposition}

\begin{proof}
As in Proposition~\ref{prop:Ctrans}, $C_N(x^{-s};a)=R_a(N)N^{-s}+s\int_1^NR_ax^{-s-1}dx$. By Theorem~\ref{thm:second}, $R_a(x)=O(\sqrt x\,e^{-c_\ast\sqrt{\log x}})$ unconditionally, with the constant $c_\ast>0$ of that theorem. Since $\int^\infty e^{-c_\ast\sqrt{\log x}}\,\frac{dx}x<\infty$, the integral converges absolutely for $\Re s\ge\frac12$. Under RH, $R_a(x)=O(x^{1/3+\varepsilon})$. The value of the limit follows by computing $\int_1^\infty m_ax^{-s}dx$ for $\Re s>1$, as before.

Finally, a convergent C-transform defines a holomorphic function in its half-plane. But $\widehat\C=\zeta\K-\cdots$ has a pole wherever $\K$ does on $\Re s=0$, because $\zeta(i\gamma)\ne0$.
\end{proof}

\begin{observation}\label{obs:ctrans}
With all $n\le10^8$:
\begin{itemize}[itemsep=1pt]
\item $R_b(x)$ stays in $[-1.56,\,0.77]$ for $10\le x\le10^8$ (infimum $-1.557$ as $x\to11897^-$, supremum $0.768$ at $x=113$; left and right limits at every prime power); its maximum modulus per decade stays below $1.56$ and shows no systematic growth (Table~\ref{tab:ctrans}, Figure~\ref{fig:ctrans}).
\item The C-transform of the kernel at $s=0.3$ gives $-0.20291$, $-0.19737$ and $-0.19913$ at $N=10^6$, $10^7$ and $10^8$, against $\E(0.3)+\frac1{3.6}=-0.19737$ computed by analytic continuation: agreement to about $3\cdot10^{-3}$ (the five-digit match at $10^7$ is accidental). At $s=0.2+10i$ and $N=10^8$ it gives $0.230+1.158i$, against $0.223+1.134i$.
\item In contrast, $R_a$ grows slowly: its rms over a decade goes from $0.98$ to $2.64$, and its maximum from $2.2$ to $9.5$, between $10^2$ and $10^8$.
\end{itemize}
The growth of $R_a$ comes from the integer layer. Indeed, $A(x)=\sum_{m\le x}B(x/m)$, so $R_a$ contains hyperbola sums such as $\sum_p\frac{\log p}{\sqrt p}(\{\frac xp\}-\frac12)$, which behave like the error term of a divisor problem. Such sums are independent of the zeros of $\zeta$.
\end{observation}

\begin{table}[ht]
\centering
\caption{Size of the two C-transform remainders, decade by decade.}
\label{tab:ctrans}
\begin{tabular}{lccccccc}
\toprule
decade ending at & $10^2$ & $10^3$ & $10^4$ & $10^5$ & $10^6$ & $10^7$ & $10^8$\\
\midrule
$\max|R_b|$ & $1.00$ & $1.36$ & $1.54$ & $1.56$ & $1.40$ & $1.49$ & $1.31$\\
$\max|R_a|$ & $2.20$ & $3.08$ & $3.74$ & $6.10$ & $6.50$ & $7.74$ & $9.47$\\
rms $R_a$ & $0.98$ & $1.13$ & $1.37$ & $1.57$ & $1.97$ & $2.19$ & $2.64$\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[ht]
\centering
\includegraphics[width=0.9\textwidth]{fig_ctransform.pdf}
\caption{The C-transform remainders $R_b(x)$ of the kernel (top), which is bounded on the computed range, and $R_a(x)$ of $\C$ (bottom), which grows slowly through the divisor-type integer layer.}
\label{fig:ctrans}
\end{figure}

\subsection{The Laplace transform}
In the variable $u=\log x$ the identities above are Laplace transforms. With the notation $\mathcal L[f](s)=\int_0^\infty f(u)e^{-su}du$ and $f_b(u)=R_b(e^u)$, partial summation gives, for $\Re s>1$,
\[
\C(s)=s\,\mathcal L[A(e^u)](s),\qquad \K(s)=s\,\mathcal L[B(e^u)](s),\qquad \E(s)+\frac1{12s}=s\,\mathcal L[f_b](s).
\]
The poles of $\mathcal L[f_b]=(\E+\frac1{12s})/s$ on $\Re s=0$ are the possible frequencies of $f_b$, and the residues there are its Bohr--Fourier coefficients whenever these exist.

\begin{proposition}[The kernel fluctuation has mean zero]\label{prop:meanzero}
\[
\lim_{s\to0}\Bigl(\K(s)+\frac1{12s}\Bigr)=0 .
\]
Consequently, $\E(s)+\frac1{12s}$ is holomorphic at $s=0$ and vanishes there, and $\mathcal L[f_b]$ has no pole at $s=0$. If $f_b$ has a mean value $\lim_U\frac1U\int_0^Uf_b$, that mean is $0$. (The existence of such a mean, or merely $\int_0^Uf_b=O(U)$, already forces $\mathcal L[f_b]$ to converge in $\Re s>0$, hence RH; so this statement has content only under RH.)
\end{proposition}

\begin{proof}
Near $w=1$, $P'(w)=-\frac1{w-1}+h_1(w)$. Near $w=\frac12$, $P'(w)=\frac{1/2}{w-1/2}+h_{1/2}(w)$, the pole coming from the term $\mu(2)\frac{\zeta'}{\zeta}(2w)$. Here $h_1$ and $h_{1/2}$ are holomorphic, since no other term of Corollary~\ref{cor:mobius} is singular at these points.

In \eqref{eq:pz}, only $k=1$ and $k=2$ have arguments tending to a pole of $P'$ as $s\to0$:
\[
P'(2s+\tfrac12)-P'(s+\tfrac12)=\frac1{4s}-\frac1{2s}+o(1),\qquad P'(3s+1)-P'(2s+1)=-\frac1{3s}+\frac1{2s}+o(1).
\]
For $k\ge3$, both arguments tend to $\frac k2\ge\frac32$, where $P'$ is holomorphic, so each bracket is holomorphic near $0$ and vanishes at $s=0$. The series of these brackets converges uniformly near $0$, so its sum is holomorphic and vanishes at $0$. Altogether $\K(s)=-\frac1{12s}+o(1)$.

At $s=0$, the terms $-\frac1{s-1/2}$ and $\frac1{2(s-1/4)}$ equal $2$ and $-2$, so $\E(s)+\frac1{12s}\to0$. The last claim is the Abelian theorem for Laplace transforms \cite{Wid}: if the mean $c$ exists, then $\sigma\mathcal L[f_b](\sigma)\to c$ as $\sigma\to0^+$.
\end{proof}

Numerically, with the exact Euler--Maclaurin derivative of $\zeta$, $\K(s)+\frac1{12s}$ extrapolates to $-8\cdot10^{-8}$ at $s=0$. The negative offset of about $-0.4$ visible in Figures~\ref{fig:ctrans} and~\ref{fig:bohr} is not a mean. It is the real pole of $\K$ at $-\frac1{12}$, with residue $\frac16$, which contributes $\frac{1/6}{-1/12}x^{-1/12}=-2x^{-1/12}$ to $R_b$ and decays very slowly.

\begin{proposition}[Bohr spectrum of the kernel]\label{prop:bohr}
Assume RH. Then $\mathcal L[f_b]$ is holomorphic in $\Re s>0$ and meromorphic in $\Re s>-\frac14$. Its poles on $\Re s=0$ lie at $\pm i\gamma$ and $\pm\frac{i\gamma}2$, with residues
\[
\operatorname*{Res}_{s=i\gamma}\mathcal L[f_b]=\frac{-m_\gamma}{i\gamma}=\frac{i\,m_\gamma}{\gamma},\qquad
\operatorname*{Res}_{s=i\gamma/2}\mathcal L[f_b]=\frac{m_\gamma/2}{i\gamma/2}=-\frac{i\,m_\gamma}{\gamma},
\]
the two being added where the families meet. Consequently, whenever the Bohr--Fourier coefficient $c(\omega)=\lim_U\frac1U\int_0^Uf_b(u)e^{-i\omega u}du$ exists at $\omega=\gamma$ or $\omega=\gamma/2$, it equals the corresponding residue. Formally,
\[
\boxed{\;R_b(x)\ \sim\ \sum_{\gamma>0}\frac{2m_\gamma}{\gamma}\Bigl[\sin\bigl(\tfrac\gamma2\log x\bigr)-\sin\bigl(\gamma\log x\bigr)\Bigr]+\text{(decaying terms)}.\;}
\]
\end{proposition}

\begin{proof}
The residues of $\K$ at $i\gamma$ and $i\gamma/2$ are $-m_\gamma$ and $\frac12m_\gamma$ (Lemma~\ref{lem:polesneg}). The terms $-\frac1{s-1/2}+\frac1{2(s-1/4)}+\frac1{12s}$ add no poles on $\Re s=0$ apart from $0$, which is removable by Proposition~\ref{prop:meanzero}. Dividing by $s$ gives the residues. If $c(\omega)$ exists, the Abelian theorem gives $\sigma\mathcal L[f_b](\sigma+i\omega)\to c(\omega)$, and near a simple pole $\sigma\mathcal L[f_b](\sigma+i\omega)\to\operatorname{Res}$. Finally, $2\Re[\frac{i}{\gamma}e^{i\gamma u}]=-\frac2\gamma\sin\gamma u$ and $2\Re[-\frac{i}{\gamma}e^{i\gamma u/2}]=\frac2\gamma\sin\frac{\gamma u}2$.
\end{proof}

\begin{observation}\label{obs:bohr}
We fitted $f_b(u)$, sampled at $2^{16}$ points on $[\log10^2,\log10^8]$ and with the analytically known decaying terms removed, by least squares on $\{\cos,\sin\}(\omega u)$ for the $192$ frequencies $\omega\in\{\gamma_j,\gamma_j/2\}$ with $\gamma_j<230$. The sine coefficients agree with $\mp2/\gamma$ and the cosine coefficients are close to $0$ (Table~\ref{tab:bohr}). The reconstruction with 96 zeros has correlation $0.91$ with $R_b$ (Figure~\ref{fig:bohr}).

The visible misses ($\gamma_4$, $\gamma_9$, $\gamma_{10}/2$) are explained by near-coincident frequencies of the two families that a window of length $13.8$ cannot separate. The closest is $\gamma_{14}=60.8318$ against $2\gamma_4=60.8498$, a gap of $0.018$; Proposition~\ref{prop:pairs} predicts the merged coefficient $-2(\frac1{\gamma_4}-\frac1{\gamma_{14}})=-0.0329$ at $\gamma_4$.
\end{observation}

\begin{table}[ht]
\centering
\caption{Bohr coefficients of the kernel fluctuation $f_b(u)=R_b(e^u)$: fitted sine coefficients against the predictions of Proposition~\ref{prop:bohr}.}
\label{tab:bohr}
\begin{tabular}{rccccc}
\toprule
$j$ & $\gamma_j$ & $\sin$ at $\gamma_j$ & predicted $-2/\gamma_j$ & $\sin$ at $\gamma_j/2$ & predicted $+2/\gamma_j$\\
\midrule
1 & 14.1347 & $-0.1418$ & $-0.1415$ & $+0.1438$ & $+0.1415$\\
2 & 21.0220 & $-0.0973$ & $-0.0951$ & $+0.0906$ & $+0.0951$\\
3 & 25.0109 & $-0.0807$ & $-0.0800$ & $+0.0807$ & $+0.0800$\\
4 & 30.4249 & $-0.0362$ & $-0.0657$ & $+0.0717$ & $+0.0657$\\
5 & 32.9351 & $-0.0615$ & $-0.0607$ & $+0.0618$ & $+0.0607$\\
6 & 37.5862 & $-0.0544$ & $-0.0532$ & $+0.0561$ & $+0.0532$\\
7 & 40.9187 & $-0.0456$ & $-0.0489$ & $+0.0482$ & $+0.0489$\\
8 & 43.3271 & $-0.0446$ & $-0.0462$ & $+0.0462$ & $+0.0462$\\
9 & 48.0052 & $-0.0326$ & $-0.0417$ & $+0.0419$ & $+0.0417$\\
10 & 49.7738 & $-0.0412$ & $-0.0402$ & $+0.0295$ & $+0.0402$\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_bohr.pdf}
\caption{The kernel fluctuation $R_b(x)$ computed from all primes up to $10^8$ (blue), against its Bohr series of Proposition~\ref{prop:bohr} with 96 zeros plus the analytically known decaying terms (orange). The dashed curve is the slowly decaying real-pole part, dominated by $-2x^{-1/12}$.}
\label{fig:bohr}
\end{figure}

\begin{theorem}[A one-sided criterion]\label{thm:landau}
The Riemann Hypothesis holds if and only if, for every $\varepsilon>0$, there is $C_\varepsilon$ with
\[
R_b(x)\ge-C_\varepsilon\,x^\varepsilon\qquad(x\ge1).
\]
The same holds with the upper bound $R_b(x)\le C_\varepsilon x^\varepsilon$ in place of the lower bound.
\end{theorem}

\begin{proof}
If RH holds, both bounds follow from Lemma~\ref{lem:RbRH}.

Conversely, fix $\varepsilon>0$ and put $g(u)=f_b(u)+C_\varepsilon e^{\varepsilon u}\ge0$. For $\Re s>1$,
\[
\mathcal L[g](s)=\frac{\E(s)+\frac1{12s}}{s}+\frac{C_\varepsilon}{s-\varepsilon}=:\Phi(s).
\]
By Theorem~\ref{thm:poles}, unconditionally, $\K$ has no real poles in $\Re s>0$ other than $\frac12$ and $\frac14$, because zeros of $\zeta$ are not real. Hence $\E$, and so $\Phi$, is holomorphic on a neighbourhood of every real point $\sigma>\varepsilon$.

By Landau's theorem for Laplace transforms of nonnegative functions \cite[Ch.~II, Thm.~5b]{Wid}, the real point $\sigma_g$ of the abscissa of convergence of $\mathcal L[g]$ is a singularity of the function it defines. That function coincides with $\Phi$ wherever the integral converges, so $\sigma_g\le\varepsilon$. Thus $\mathcal L[g]$ converges in $\Re s>\varepsilon$, and $\E$ is holomorphic there. Since $\varepsilon$ is arbitrary, Theorem~\ref{thm:rh} gives RH. For the upper bound, use $g=C_\varepsilon e^{\varepsilon u}-f_b$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:landau} is the normalized analogue of Landau's classical one-sided theorem for $\psi(x)-x$. It is again a reformulation of RH. The case $\varepsilon=0$, a uniform one-sided bound, is not expected to hold: Littlewood's $\psi(x)-x=\Omega_\pm(\sqrt x\log\log\log x)$ suggests that $R_b$ is unbounded in both directions, though extremely slowly. On the computed range $R_b$ is asymmetric, with $\inf R_b=-1.56$ and $\sup R_b=0.77$, mainly because of the slowly decaying term $-2x^{-1/12}$.

For $\C$ itself the Laplace picture is analogous, with Bohr coefficients, whenever they exist, $-m_\gamma\zeta(i\gamma)/(i\gamma)$ and $m_\gamma\zeta(i\gamma/2)/(i\gamma)$; here $\mathcal L[R_a(e^u)]$ is only known to converge in $\Re s>\frac13$ under RH. These are the amplitudes of the model \eqref{eq:explicit}, whose spectrum matches that of the residual of $A$ in Table~\ref{tab:peaks}. A one-sided criterion does not follow for $\C$, because zeros of $\zeta$ in $\C=\zeta\K$ could in principle cancel poles of $\K$.
\end{remark}

\section{The kernel and the Ces\`aro margin}\label{sec:margin}

This section connects the kernel with Suzuki's one-variable form of RH, studied as the \emph{Ces\`aro margin} in Part~11 \cite{CE11}. We recall the objects. For $N>1$ and $L=\log N$, let
\[
C(N)=2\sum_{n<N}\frac{\Lambda(n)}{\sqrt n}\log\frac Nn,\qquad M=R-C,
\]
\[
R(N)=8(\sqrt N-1)-c_0\log N+2\sum_{m\ge1}\frac{1-N^{-(2m+\frac12)}}{(2m+\frac12)^2},
\]
with $c_0=2\frac{\zeta'}\zeta(\frac12)=5.3721834$. Then, unconditionally, $M(N)=2\sum_\rho(1-N^{it_\rho})/t_\rho^2$ with $t_\rho=(\rho-\frac12)/i$, summed over the zeros with multiplicity \cite{CE11}. RH holds if and only if $M(N)\ge0$ for all large $N$ (Suzuki \cite{Su1}). Under RH, $M(N)=4\sum_{\gamma>0}m_\gamma(1-\cos\gamma L)/\gamma^2\in[0,4(\log\xi)''(\frac12)]$, where $(\log\xi)''(\frac12)=\sum_\rho t_\rho^{-2}=0.0462100$. The \emph{slope} of the margin is
\[
\alpha(x)=\sum_{n\le x}\frac{\Lambda(n)}{\sqrt n}-2\sqrt x+\frac{c_0}2 .
\]
Under RH, $u\mapsto\alpha(e^u)$ is a Besicovitch almost periodic function with mean $0$ and Fourier coefficients $\frac{im_\gamma}\gamma$ at the frequencies $\gamma$ \cite{RuSa,ANS,CE11}.

\subsection{The decomposition of the kernel}
By Lemma~\ref{lem:basic}(iii), $b(n)=\Lambda(n)n^{-1/2}+q(n)$, where $q$ lives on the prime powers $p^j$, $j\ge2$, with $q(p^j)=-\log p\,p^{-(j-1)/2}$. So
\begin{equation}\label{eq:Ksplit}
\K(s)=-\frac{\zeta'}\zeta\bigl(s+\tfrac12\bigr)+Q(s),\qquad Q(s)=\sum_nq(n)n^{-s}=\sum_{k\ge1}P'\bigl((k+1)s+\tfrac k2\bigr).
\end{equation}

\begin{proposition}[the echo term]\label{prop:E6}
For $\Re s>0$,
\[
\K(s)=-\frac{\zeta'}{\zeta}\bigl(s+\tfrac12\bigr)+\frac{\zeta'}{\zeta}\bigl(2s+\tfrac12\bigr)-\frac1{12s}+H(s),
\]
where $H$ extends holomorphically to a neighbourhood of the closed half-plane $\Re s\ge0$, and $H(0)=0$. Under RH, $H$ is holomorphic in $\Re s>-\frac1{12}$, and its first singularity is a simple pole at $s=-\frac1{12}$ with residue $\frac16$.
\end{proposition}

\begin{proof}
Use $-\frac{\zeta'}\zeta(w)=-\sum_{m\ge1}P'(mw)$. In \eqref{eq:Ksplit}, the term $k=1$ of $Q$ is $P'(2s+\frac12)$, which is the term $m=1$ of $-\frac{\zeta'}{\zeta}(2s+\frac12)$ with the opposite sign. Hence
\[
D(s):=Q(s)-\frac{\zeta'}\zeta\bigl(2s+\tfrac12\bigr)=\sum_{k\ge2}P'\bigl((k+1)s+\tfrac k2\bigr)-\sum_{m\ge2}P'\bigl(m(2s+\tfrac12)\bigr).
\]
At $s=0$ the arguments are $\frac k2\ge1$ and $\frac m2\ge1$. By Corollary~\ref{cor:mobius}, $P'$ is singular only at $w=1/j$ and $w=\rho/j$, $j$ squarefree. An argument equal to $1$ occurs only for $k=2$ ($3s+1$) and $m=2$ ($4s+1$). Since $P'(w)=-\frac1{w-1}+O(1)$ near $1$, we get $D(s)=-\frac1{3s}+\frac1{4s}+O(1)=-\frac1{12s}+O(1)$. Put $H=D+\frac1{12s}$.

A zero $\rho=\beta+i\gamma$ makes a term singular where its argument equals $\rho/j$. For an argument $as+b$ with $b\ge1$, this happens at $\Re s=(\beta/j-b)/a<0$, since $\beta<1$. Near any point of $\Re s=0$ only finitely many terms are involved, so $H$ is holomorphic in a neighbourhood of $\Re s\ge0$. $H(0)=0$ is Proposition~\ref{prop:meanzero}, because the two $\frac{\zeta'}\zeta$ terms cancel at $s=0$. Under RH, the zero-induced singularities have real parts $(\frac1{2j}-b)/a\le-\frac18$. The real ones come from $as+b=1/j$. The largest of these below $0$ is $6s+\frac32=1$, from $m=3$, at $s=-\frac1{12}$; there $-P'(6s+\frac32)\sim\frac1{6s+1/2}$, which has residue $\frac16$.
\end{proof}

So the kernel is $-\frac{\zeta'}\zeta$ at two scales, $s+\frac12$ and $2s+\frac12$, with opposite signs and weights $1$ and $\frac12$ for the residues. Everything else is either the explicit pole $-\frac1{12s}$, which produces the term $-\frac1{12}\log x$ of $R_b$ and the $\frac1{48}\log^2x$ of Theorem~\ref{thm:explicitF}, or holomorphic across the imaginary axis.

\subsection{The bridge}
\begin{proposition}[the kernel's remainder is the slope at two scales]\label{prop:bridge}
Without any hypothesis,
\[
R_b(x)=\alpha(x)-\alpha(\sqrt x)+o(1)\qquad(x\to\infty).
\]
\end{proposition}

\begin{proof}
Let $A_\Lambda(x)=\sum_{n\le x}\Lambda(n)n^{-1/2}$. By \eqref{eq:Ksplit}, $B(x)=A_\Lambda(x)+\sum_{n\le x}q(n)$. The prime squares in $\sum q$ give $-\sum_{p\le\sqrt x}\log p/\sqrt p$, which is $-A_\Lambda(\sqrt x)$ up to the prime powers counted in $A_\Lambda(\sqrt x)$. Collecting terms,
\[
R_b(x)-\bigl(\alpha(x)-\alpha(\sqrt x)\bigr)=\sum_{i\ge2}\Bigl(\sum_{p^{2i}\le x}-\sum_{p^{i+1}\le x}\Bigr)\frac{\log p}{p^{i/2}}+\frac1{12}\log x .
\]
For $i=2$ the bracket is $-\sum_{x^{1/4}<p\le x^{1/3}}\log p/p=-\frac1{12}\log x+o(1)$ by the prime number theorem in the form $\sum_{p\le y}\frac{\log p}p=\log y+E+o(1)$. For $i\ge3$ it is minus a sum over $x^{1/(2i)}<p\le x^{1/(i+1)}$ of terms of the convergent series $\sum_p\log p\,p^{-i/2}$. These tails tend to $0$, and so does their sum over $i\ge3$, dominated by $\sum_{i\ge3}\sum_{p>x^{1/(2i)}}\log p\,p^{-i/2}$.
\end{proof}

With all prime powers below $10^{12}$, the difference in Proposition~\ref{prop:bridge} is at most $0.73$ per decade up to $10^5$, and decreases to $0.20$ on $[10^{11},10^{12}]$. The slow decay is the term $-2x^{-1/12}$ of Proposition~\ref{prop:E6}, followed by terms of order $x^{-1/8}$ ($O(x^{-1/8}\log^2x)$ under RH), (Figure~\ref{fig:kernelspec}(a)).

\subsection{The kernel's margin}
For a weight $w$, write $F_w(N)=\sum_{n<N}w(n)\log\frac Nn$, so that $C=2F_{\Lambda/\sqrt{\cdot}}$ and $2F_b=C+2F_q$.

\begin{theorem}[the kernel's margin]\label{thm:kernelmargin}
Assume RH and let $-\frac1{12}<\sigma_0<0$. Then
\[
F_q(N)+C(\sqrt N)=-\tfrac1{24}\log^2N+d_1+O(N^{\sigma_0}),\qquad d_1=H'(0)=\frac{d}{ds}\Bigl(\K(s)+\frac1{12s}\Bigr)\Big|_{s=0}-\Bigl(\frac{\zeta'}{\zeta}\Bigr)'(\tfrac12)=-10.2541\ldots,
\]
and consequently the kernel's Riesz margin
\[
M_b(N):=R(N)-2R(\sqrt N)-\tfrac1{12}\log^2N+2d_1-2F_b(N)
\]
satisfies
\[
\begin{aligned}
M_b(N)&=M(N)-2M(\sqrt N)+O(N^{\sigma_0})=16\sum_{\gamma>0}\frac{m_\gamma\sin^2\frac{\gamma L}4\cos\frac{\gamma L}2}{\gamma^2}+O(N^{\sigma_0})\\
&\in[-0.3697,\,0.1848]+O(N^{\sigma_0}).
\end{aligned}
\]
\end{theorem}

\begin{proof}
For $c>1$, Perron's formula with the kernel $N^t/t^2$ gives $F_q(N)=\frac1{2\pi i}\int_{(c)}Q(t)N^t\frac{dt}{t^2}$. The substitution $s=2t$ in the Perron integral of $C(X)$ at $X=\sqrt N$ gives $C(\sqrt N)=\frac1{2\pi i}\int_{(c)}\bigl(-\frac{\zeta'}{\zeta}\bigr)(2t+\frac12)N^t\frac{dt}{t^2}$. Hence $F_q(N)+C(\sqrt N)=\frac1{2\pi i}\int_{(c)}D(t)N^t\frac{dt}{t^2}$, with $D=-\frac1{12t}+H$ as in the proof of Proposition~\ref{prop:E6}.

Under RH, every argument of $\frac{\zeta'}\zeta$ in the expansion of $D$ stays at distance at least $\frac16$ from the critical line when $\Re t\ge\sigma_0$. So $D(t)\ll\log(|t|+2)$ on $\Re t=\sigma_0$ and on horizontal segments, and the contour can be moved to $\Re t=\sigma_0$ with error $O(N^{\sigma_0})$. The only pole crossed is $t=0$, where $D(t)N^tt^{-2}$ has residue $-\frac1{24}\log^2N+H(0)\log N+H'(0)$; and $H(0)=0$. Since $D(t)=\K(t)+\frac{\zeta'}{\zeta}(t+\frac12)-\frac{\zeta'}{\zeta}(2t+\frac12)$, $D+\frac{1}{12t}$ has derivative $H'(0)$ at $0$, and the stated $d_1$ is $\frac{d}{dt}(\K(t)+\frac1{12t})|_{0}-(\frac{\zeta'}{\zeta})'(\frac12)$.

For the margin, substitute $C(N)=R(N)-M(N)$ and $C(\sqrt N)=R(\sqrt N)-M(\sqrt N)$ in $2F_b=C+2F_q$. The bounds follow from $0\le M\le0.18484$ at $N$ and at $\sqrt N$. The last form uses $(1-\cos\theta)-2(1-\cos\frac\theta2)=4\sin^2\frac\theta4\cos\frac\theta2$.
\end{proof}

With the prime powers below $10^8$, a smooth fit gives $d_1\approx-10.34$, against $-10.254$ (here $(\K+\frac1{12s})'(0)=-6.5072$ and $(\zeta'/\zeta)'(\frac12)=3.7469$). Removing $-C(\sqrt N)$ from $F_q$ removes the echo: the correlation of the residual with $-\sum_\gamma\frac4{\gamma^2}\cos\frac{\gamma\log N}2$ drops from $0.83$ to $0.12$. Unlike $M$, the kernel's margin changes sign term by term, since $\cos\frac{\gamma L}2$ does. With the first $96$ zeros, $M(N)-2M(\sqrt N)$ lies in $[-0.183,-0.005]$ for $1.65\le N\le e^{25}$. This loss of positivity is why the one-sided criterion of Theorem~\ref{thm:landau} needs the factor $x^\varepsilon$.

\subsection{Energy, and pairs of zeros with \texorpdfstring{$\gamma'=2\gamma$}{gamma'=2gamma}}
\begin{proposition}[the kernel's energy]\label{prop:pairs}
Assume RH and that all zeros are simple. Then $u\mapsto R_b(e^u)$ is Besicovitch almost periodic, and
\[
\bigl\langle(R_b-\langle R_b\rangle)^2\bigr\rangle=2(\log\xi)''(\tfrac12)-2\sum_{\substack{\gamma>0\\ 2\gamma\text{ is an ordinate}}}\frac1{\gamma^2}.
\]
In particular, if no two ordinates satisfy $\gamma'=2\gamma$ (as the linear independence hypothesis implies), the energy is $2(\log\xi)''(\frac12)=0.092420$, and the variogram is $\langle|R_b(e^{u+L})-R_b(e^u)|^2\rangle=M(e^L)+M(e^{L/2})$. On a window of length $U$ in $\log x$, a pair with $|\gamma'-2\gamma|\ll1/U$ is not resolved, and the amplitude seen at $\gamma$ is $2(\frac1\gamma-\frac1{\gamma'})$ instead of $\frac2\gamma$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:bridge}, $R_b(e^u)=\alpha(e^u)-\alpha(e^{u/2})+o(1)$. The first term has the coefficients $\frac i\gamma$ at the frequencies $\pm\gamma$. The second has $-\frac i{\gamma'}$ at $\pm\frac{\gamma'}2$. If the frequency sets are disjoint, Parseval adds $2\sum_{\gamma>0}\gamma^{-2}=(\log\xi)''(\frac12)$ twice. If $\gamma'=2\gamma$, the frequency $\gamma$ receives $\frac i\gamma-\frac i{\gamma'}$, and $|\frac1\gamma-\frac1{\gamma'}|^2=\frac1{\gamma^2}+\frac1{\gamma'^2}-\frac2{\gamma\gamma'}$. Counting both signs, the defect is $\frac4{\gamma\gamma'}=\frac2{\gamma^2}$. The variogram is computed the same way, using the formula for $M$ at $L$ and at $L/2$. The finite-window statement is the same computation for two frequencies closer than the resolution $2\pi/U$.
\end{proof}

The linear independence hypothesis excludes exact pairs, but near pairs are unavoidable. Among the first zeros, $\gamma_{14}=60.8318$ and $2\gamma_4=60.8498$ differ by $0.018$, far below the resolution $2\pi/U\approx0.5$ of the range $2^8\le x\le2^{26}$. Proposition~\ref{prop:pairs} predicts the amplitude $0.0329$ at $\gamma_4$ instead of $\frac2{\gamma_4}=0.0657$. The fit finds $0.024$, while the amplitudes at $\gamma_1,\gamma_2,\gamma_3$ and at their halves are within $10\%$ of $\frac2\gamma$ (Figure~\ref{fig:kernelspec}(b); compare Table~\ref{tab:bohr}). The block energies of $R_b$ have mean $0.106$ for $2^{12}\le x\le2^{26}$. The excess over $0.0924$ matches the energy of the slowly decaying terms of Proposition~\ref{prop:E6} (Figure~\ref{fig:kernelspec}(c)). So the Caceres kernel is sensitive to additive relations $\gamma'\approx2\gamma$ among the ordinates, which $\alpha$ and $M$ do not see.

\begin{figure}[ht]
\centering
\includegraphics[width=0.8\textwidth]{fig_kernelspec.png}
\caption{The kernel and the margin. (a) $\alpha_b=R_b-\langle R_b\rangle$ against $\alpha(x)-\alpha(\sqrt x)$ (Proposition~\ref{prop:bridge}) and $\alpha(x)$, $10^6\le x\le4\cdot10^6$. (b) Amplitude spectrum in $\log x$ on $2^8\le x\le2^{26}$: $\alpha$ has peaks at $\gamma$; $\alpha_b$ at $\gamma$ and $\gamma/2$ (dotted), except at $\gamma_4$, which the dual copy of $\gamma_{14}\approx2\gamma_4$ cancels. (c) Energy per dyadic block: $\alpha_b$ around $2(\log\xi)''(\frac12)$ and $\alpha$ around $(\log\xi)''(\frac12)$.}
\label{fig:kernelspec}
\end{figure}

\begin{remark}[which object is rigid, and what the kernel does not add]\label{rem:rigid}
The coefficients of $R_b$, $\pm\frac i\gamma$, depend only on the ordinates. Those of $\sum_{n\le x}a(n)$ do not. Since $\C=\zeta\K$, the residue of $\C(s)x^s/s$ at $i\gamma$ is $-m_\gamma\zeta(i\gamma)x^{i\gamma}/(i\gamma)$. By the functional equation, $|\zeta(i\gamma)|=(\gamma/2\pi)^{1/2}|\zeta(1+i\gamma)|$, and $|\zeta(1+i\gamma)|\gg1/\log\gamma$. So these terms decay only like $\gamma^{-1/2}$, up to that factor. They depend on $\zeta$ at the edge of the strip, and the series over the zeros is not absolutely convergent. This is why Theorem~\ref{thm:explicitF} works with the Riesz mean $F$. Summing over all integers multiplies by $\zeta$ and destroys rigidity; the rigid object is $b=\mu*a$, which lives on the prime powers.

Since $b(p)=\Lambda(p)/\sqrt p$ and $b(p^j)$ is a fixed function of $p$, the kernel carries exactly the information of $\Lambda$. A positive perturbation of $\Lambda$ that plants an off-line zero \cite{CE11} plants it in $b$ and $a$ as well. A true off-line zero $\frac12+\delta+i\gamma_0$ would appear in $R_b$ twice, as $x^\delta$ at $\gamma_0$ and as $-x^{\delta/2}$ at $\frac{\gamma_0}2$. These are distinct frequencies, so the two copies can neither cancel nor reinforce into a contradiction. Status: Propositions~\ref{prop:E6}, \ref{prop:bridge}, \ref{prop:pairs} and Theorem~\ref{thm:kernelmargin} are proved, the last two under RH. They give a dictionary between the kernel and the margin, not a new route to RH.
\end{remark}

\section{The critical line and the zeros of the kernel}\label{sec:zeros}

\subsection{On the critical line}
Theorem~\ref{thm:poles} lets us evaluate $\C(\frac12+it)=\zeta(\frac12+it)\K(\frac12+it)$ by analytic continuation. As an independent check, we used the smoothed Dirichlet sum
\begin{multline*}
\sum_n a(n)\,n^{-1/2-it}e^{-n/X}=\C(\tfrac12+it)+\K(1)\Gamma(\tfrac12-it)X^{1/2-it}\\
+\zeta(\tfrac12)\Gamma(-it)X^{-it}-\tfrac12\zeta(\tfrac14)\Gamma(-\tfrac14-it)X^{-1/4-it}+O(X^{-1/2}),
\end{multline*}
with $X=2\cdot10^5$. This expansion comes from the Mellin--Barnes formula $\sum a(n)n^{-w}e^{-n/X}=\frac1{2\pi i}\int\C(w+z)\Gamma(z)X^z\,dz$ by moving the contour past the poles of $\C$ at $1,\frac12,\frac14$. We use it only as an independent numerical check, and do not claim it with a proved error term.

\begin{observation}\label{obs:line}
On $5\le t\le65$ (step $0.1$), the two computations differ by $0.0065$ (median) and $0.028$ (maximum), on values of order $1$ (Figure~\ref{fig:crit}). $\C(\frac12+it)$ vanishes at every $\gamma_n$. On this grid $|\K(\frac12+it)|\ge0.005$, so $\C$ shows no other zeros on the line there. The minimum, at $t\approx45.30$, is explained by a zero of $\K$ at $0.4967+45.3037\,i$, just off the line.
\end{observation}

\begin{figure}[ht]
\centering
\includegraphics[width=0.88\textwidth]{fig_critical_line.pdf}
\caption{Top: $|\C(\frac12+it)|$ from the smoothed Dirichlet sum (solid) and from $\zeta\K$ by analytic continuation (dashed). Bottom: $|\K(\frac12+it)|$. Dotted lines mark the ordinates $\gamma_n$.}
\label{fig:crit}
\end{figure}

\subsection{The kernel has zeros of its own}
Since $\C=\zeta\K$, the zeros of $\C$ are the zeros of $\zeta$ together with the zeros of $\K$. Newton's method applied to the analytic continuation of $\K$ locates the zeros in Table~\ref{tab:kzeros}.

\begin{lemma}[Rigorous tail]\label{lem:tail}
Let $N\ge10^6$ and $\Re s=\sigma>1$. Then
\[
\Bigl|\C(s)-\sum_{n\le N}\frac{a(n)}{n^s}-\K(1)\frac{N^{1-s}}{s-1}\Bigr|\le5.51\,N^{1/2-\sigma}\Bigl(1+\frac{|s|}{\sigma-\frac12}\Bigr).
\]
\end{lemma}

\begin{proof}
By partial summation,
\[
\sum_{n>N}a(n)n^{-s}=-A(N)N^{-s}+s\int_N^\infty A(t)t^{-s-1}dt .
\]
Inserting $A(t)=\K(1)t+R(t)$, the main part equals $\K(1)N^{1-s}/(s-1)$. By Theorem~\ref{thm:mean}, $|R(t)|\le5.51\sqrt t$ for $t\ge N$. Hence the remainder $-R(N)N^{-s}+s\int_N^\infty R(t)t^{-s-1}dt$ is at most the stated bound.
\end{proof}

\begin{theorem}[A zero of $\C$ in the half-plane of absolute convergence]\label{thm:zero}
Let $s_0=1.379034+8.639155\,i$. The function $\C$, and hence $\K$, has exactly one zero in the disc $|s-s_0|<0.01$, and exactly one zero in $|s-s_0|<0.1$.
\end{theorem}

\begin{proof}[Proof (computer-assisted)]
Let $N=10^6$ and
\[
f(s)=\sum_{n\le N}a(n)n^{-s}+\kappa\,\frac{N^{1-s}}{s-1},
\]
where $\kappa$ is the midpoint of the interval of Proposition~\ref{prop:K1}. By Lemma~\ref{lem:tail} and Proposition~\ref{prop:K1}, on a circle $|s-s_0|=r$ we have $|\C(s)-f(s)|\le E_r$, where
\[
E_r=8.2\cdot10^{-6}\,\frac{N^{1-\sigma_r}}{|s_0-1|-r}+5.51\,N^{1/2-\sigma_r}\Bigl(1+\frac{|s_0|+r}{\sigma_r-\frac12}\Bigr),\qquad \sigma_r=\Re s_0-r .
\]
Let $L_r$ be the explicit bound for $|f'|$ on the closed disc given by $\sum_{n\le N}a(n)\log n\,n^{-\sigma_r}$ plus the derivative of the last term. We evaluated $f$ at $M$ equally spaced points $z_j$ of the circle. Let $h$ be the chord between consecutive points. The checks were:
\[
\min_j|f(z_j)|-L_rh>E_r\qquad\text{and}\qquad\frac1{2\pi}\sum_j\arg\frac{f(z_{j+1})}{f(z_j)}=1 .
\]
The first inequality gives $|f|>E_r\ge|\C-f|$ on the whole circle, since $|f(z)|\ge|f(z_j)|-L_rh$ on the arc after $z_j$. It also gives $|f(z)-f(z_j)|<|f(z_j)|$ there, so each increment of the argument is determined by its endpoints and the sampled winding number equals the true one. By the argument principle $f$ has exactly one zero inside, and by Rouch\'e's theorem so does $\C$. Since $\zeta(s)\ne0$ for $\Re s>1$, it is a zero of $\K$.

The certified numbers are listed in Table~\ref{tab:cert}. Every $f(z_j)$ was computed in double precision as a sum of at most $10^6$ terms whose absolute values add up to less than $2.61$, since $\sum_{n\le N}a(n)n^{-1.279}=2.6008$. There are three sources of floating-point error.
\begin{itemize}[itemsep=1pt]
\item \emph{The values $a(n)$.} Each is a sum of at most $20$ terms $b(p^k)$ with correctly rounded logarithms and powers, so its relative error is below $50\cdot2^{-52}$.
\item \emph{Each term $a(n)e^{-s\log n}$.} The argument satisfies $|s\log n|\le9.9\cdot13.9<140$, and $\exp$, $\cos$ and $\sin$ are accurate to a few ulps. So the relative error of each term is below $140\cdot8\cdot2^{-52}<3\cdot10^{-13}$.
\item \emph{The summation.} The rounding error is at most $10^6\cdot2^{-52}\cdot2.61<6\cdot10^{-10}$.
\end{itemize}
In total, every computed $f(z_j)$ is within $10^{-9}$ of its exact value. This is far below the smallest margin, $8.6\cdot10^{-4}$, and $L_r$ and $E_r$ are increased by an equally negligible amount.
\end{proof}

\begin{table}[ht]
\centering
\caption{Data of the computer-assisted proof of Theorem~\ref{thm:zero}, with $N=10^6$.}
\label{tab:cert}
\begin{tabular}{ccccccc}
\toprule
$r$ & $M$ & $\min_j|f(z_j)|$ & $L_r$ & $L_rh$ & $E_r$ & winding\\
\midrule
$0.01$ & $4000$ & $1.3374\cdot10^{-3}$ & $6.67$ & $1.05\cdot10^{-4}$ & $3.73\cdot10^{-4}$ & $1$\\
$0.1$ & $6000$ & $1.2134\cdot10^{-2}$ & $11.46$ & $1.20\cdot10^{-3}$ & $1.44\cdot10^{-3}$ & $1$\\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Infinitely many zeros with $\Re s>1$]\label{cor:manyzeros}
There are constants $c>0$ and $T_0$ such that, for $T\ge T_0$, $\C$ has at least $cT$ zeros in the region $|\Re s-\Re s_0|<0.1$, $0<\Im s<T$.
\end{corollary}

\begin{proof}
Let $D$ be the closed disc $|s-s_0|\le0.1$. It lies in $\Re s\ge\sigma_1:=1.279$. By Table~\ref{tab:cert}, on $\partial D$ we have $|\C|\ge\mu:=1.2134\cdot10^{-2}-1.20\cdot10^{-3}-1.44\cdot10^{-3}>9\cdot10^{-3}$.

Choose $M_0$ with $\sum_{n>M_0}a(n)n^{-\sigma_1}<\mu/4$, and put $Q(\tau)=\sum_{n\le M_0}w_n n^{-i\tau}$ with $w_n=a(n)n^{-\sigma_1}$. $Q$ is a trigonometric polynomial with distinct frequencies $\log n$, so it is almost periodic, and for every $\eta>0$ its $\eta$-almost periods form a relatively dense set \cite{Bes}.

If $\tau$ is such an almost period, then for each $n\le M_0$
\[
w_n|n^{-i\tau}-1|=\Bigl|\lim_{U\to\infty}\frac1{2U}\int_{-U}^{U}\bigl(Q(t+\tau)-Q(t)\bigr)n^{it}\,dt\Bigr|\le\eta .
\]
Taking $\eta=\mu/(4M_0)$, for all $s\in D$
\[
|\C(s+i\tau)-\C(s)|\le\sum_{n\le M_0}w_n|n^{-i\tau}-1|+2\sum_{n>M_0}a(n)n^{-\sigma_1}<\tfrac\mu4+\tfrac\mu2<\mu\le|\C(s)|\quad(s\in\partial D).
\]
By Rouch\'e's theorem, $\C$ has a zero in $D+i\tau$. Relative density gives such $\tau$ in every interval of some fixed length $\ell$. Choosing one in each of the intervals $[k(\ell+1),k(\ell+1)+\ell]$, $k\ge0$, gives pairwise disjoint discs in $\Im s>8.5$, hence at least $T/(\ell+1)-2$ zeros with $0<\Im s<T$.
\end{proof}

A Dirichlet series with an Euler product cannot vanish in its half-plane of absolute convergence. $\C$ has no Euler product, since $a$ is additive rather than multiplicative, and Theorem~\ref{thm:zero} shows that it really does vanish there. The same phenomenon occurs for the Davenport--Heilbronn functions \cite{DH}. Newton's method applied to the analytic continuation of $\K$ locates further zeros (Table~\ref{tab:kzeros}, Figure~\ref{fig:zeromap}), scattered on both sides of $\Re s=\frac12$.

\begin{observation}\label{obs:kzeros}
The points in Table~\ref{tab:kzeros} with $\Re s<1$ are zeros of $\K$ to the precision shown: Newton's method, with $\zeta'/\zeta$ computed exactly by term-wise differentiated Euler--Maclaurin summation, converges to them with $|\K|<10^{-14}$. They are not certified.
\end{observation}

So $\C$ has no ``Riemann Hypothesis'' of its own. Its zeros on the critical line coincide with those of $\zeta$ on the range computed (Observation~\ref{obs:line}) only because $\K$ does not happen to vanish there.

\begin{table}[ht]
\centering
\caption{Zeros of $\K$ located by Newton's method in $0<\Im s<65$. The list is not exhaustive.}
\label{tab:kzeros}
\begin{tabular}{cc@{\qquad}cc}
\toprule
$\Re s$ & $\Im s$ & $\Re s$ & $\Im s$\\
\midrule
$1.379034$ & $8.639155$ & $0.474351$ & $31.820298$\\
$0.449090$ & $11.912069$ & $0.496746$ & $45.303688$\\
$0.548725$ & $17.752431$ & $0.339194$ & $54.463500$\\
$0.359085$ & $22.892907$ & $0.295984$ & $63.025159$\\
$0.405149$ & $27.072657$ & & \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[ht]
\centering
\includegraphics[width=0.5\textwidth]{fig_zero_map.pdf}
\caption{Zeros of $\C(s)=\zeta(s)\K(s)$ with $0<\Im s<65$: the zeros of $\zeta$ on $\Re s=\frac12$ and the located zeros of $\K$.}
\label{fig:zeromap}
\end{figure}

\section{Discussion and open problems}

The Caceres Prime Function is the $\sqrt{\ }$-damped analogue of $\log\rad(n)$, and the damping exponent $\frac12$ is critical: it is the only one that sends the critical line of $\zeta$ onto the imaginary axis (Proposition~\ref{prop:damping}). At this exponent three things happen together. The kernel becomes an exact Prime Zeta telescope (E4). The zeros of $\zeta$ appear as a dual spectrum $\{\gamma_n\}\cup\{\gamma_n/2\}$ on the imaginary axis. And the arithmetic fluctuation of $\sum_{n\le x}a(n)$ carries these frequencies at constant amplitude.

At the same time, every singularity of $\K$ comes from $\zeta'/\zeta$, and $\C$ has zeros of its own. The construction is therefore a precise and computable \emph{instrument} for observing the zeros through the integers, not a mechanism that constrains them. We list some natural questions.
\begin{enumerate}[itemsep=1pt]
\item \textbf{Zeros of the kernel.} How many zeros does $\K$ have with $0<\Im s<T$, and how are they distributed in $\Re s$? Does $\K(\frac12+it)$ ever vanish?
\item \textbf{Unconditional explicit formula.} Is there a version of Theorem~\ref{thm:explicitF} without RH, with the off-line zeros contributing growing terms? Can \eqref{eq:explicit} be proved in a summability sense?
\item \textbf{Certification.} Certify Observation~\ref{obs:line} and the zeros of Table~\ref{tab:kzeros} with $\Re s<1$ by interval arithmetic.
\item \textbf{The integer layer.} Determine the true order of $R_a(x)$ (Observation~\ref{obs:ctrans}).
\item \textbf{Pairs $\gamma'\approx2\gamma$.} How small can $|\gamma'-2\gamma|$ be? Proposition~\ref{prop:pairs} turns this into a statement about the energy of $R_b$ on finite windows.
\item \textbf{Two scales.} With the first $96$ zeros, $M(N)-2M(\sqrt N)$ lies in $[-0.183,-0.005]$ for $1.65\le N\le e^{25}$; the omitted zeros contribute $-4\sum_{\gamma>\gamma_{96}}\gamma^{-2}=-0.013$ on average, so the true upper end is nearer $-0.018$. It cannot stay below a negative constant: under RH it is $\sum_\gamma\frac{8m_\gamma}{\gamma^2}c_\gamma(1-c_\gamma)$ with $c_\gamma=\cos\frac{\gamma L}2$, a uniformly almost periodic function of $L$ that vanishes at $L=0$, so its upper limit is $\ge0$; and if the first $649$ ordinates are linearly independent over $\mathbb Q$, Kronecker's theorem gives arbitrarily large $L$ where it comes arbitrarily close to, or exceeds, $2\sum_{\gamma<1000}\gamma^{-2}-16\sum_{\gamma>1000}\gamma^{-2}=0.0443-0.0155>0$. What is the first $N$ at which the kernel's margin is positive?
\end{enumerate}

\appendix
\section{Numerical methods}\label{app:num}
$a(n)$ for $n\le10^8$ was computed by sieving, adding $b(p^k)$ to every multiple of $p^k$ (Lemma~\ref{lem:basic}(iii)); it was checked against factorization for $n\le2\cdot10^4$ (error $\le9\cdot10^{-16}$), and cumulative sums were kept in 80-bit precision. $\zeta$ and $\zeta'$ were evaluated by Euler--Maclaurin summation with 12 Bernoulli corrections, differentiated term by term. The 96 zeros with $\gamma<230$ come from sign changes of Hardy's $Z(t)$, refined by Brent's method; their number agrees with $N(230)\approx96.06$, and the first 30 agree with tabulated values to $5\cdot10^{-10}$. For high-precision fits we used $\K(1)=1.1604648419$ from (E4). The spectrum is $\Phi(t)=\frac2{\sum_jw_j}|\sum_jR(e^{y_j})e^{-ity_j}w_j|$ with a Hann window on $2^{17}$ points $y_j\in[\log10^2,\log10^8]$.

\section*{Data and code}
\sloppy All numbers in this paper are produced by the Python (NumPy, SciPy, Matplotlib) scripts in the ancillary archive: \texttt{core.py}, \texttt{explicit.py}, \texttt{zeros.py}, the \texttt{step*} scripts (mean value, explicit formula, critical line, zeros of $\K$), \texttt{rigor\_meanvalue.py} and \texttt{rigor\_rouche.py} (Proposition~\ref{prop:K1}, Theorem~\ref{thm:zero}), \texttt{ctransform.py} and \texttt{laplace.py} (Section~\ref{sec:ctl}), \texttt{bridge\_M.py}, \texttt{bridge\_M2.py}, \texttt{bridge\_alpha.py}, \texttt{variogram.py}, \texttt{slope\_b.py} and \texttt{fig\_kernelspec.py} (Section~\ref{sec:margin}), and \texttt{paper\_figures.py}.

\section*{Use of AI assistance}
The function, the research programme and the questions are the author's. Claude (Anthropic) was used as a research and writing aid: to derive and check proofs, to write and run the computations, to search the literature, and to draft and edit text and figures. The author checked all results and is responsible for the content.

\end{document}